\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1.18in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\numberwithin{equation}{section}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\rank}{rank}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\Av}{Av}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\re}{Re}
\newcommand{\eps}{\varepsilon}
\newcommand{\cI}{\mathcal I}
\newcommand{\cA}{\mathcal A}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\dn}[1]{\mathfrak d(#1)}
\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\db}{\,\mathrm d\bar}
\newcommand{\T}[1]{\mathsf T(#1)}
\newcommand{\HS}[1]{\|#1\|_{\mathrm{HS}}}
\newcommand{\tn}[1]{\|#1\|_{\mathrm{tr}}}
\newcommand{\D}{\mathcal D}
\newcommand{\calR}{\mathcal R}
\newcommand{\calB}{\mathcal B}
\newcommand{\calL}{\mathcal L}
\newcommand{\ind}{\mathfrak n}
\newcommand{\Om}{\Omega}

\title[The Dirichlet P\'olya inequality in high dimensions]
{The Dirichlet P\'olya inequality in sufficiently high dimensions}
\hypersetup{pdftitle={The Dirichlet P\'olya inequality in sufficiently high dimensions}}
\date{}

\author{Xiang He}
\thanks{X. He is partially supported by the China Postdoctoral Science Foundation  (Grant No.~2024M761591) and the National Natural Science Foundation of China (Grant  No.~12601107).}
\address{Yau Mathematical Sciences Center\\
	Tsinghua University\\
	Beijing, 100084\\ P.R. China}
\email{x-he@mail.tsinghua.edu.cn}

\author{Quanyu Tang}
\thanks{Q. Tang is partially supported by the National Key Research and Development Program of China (Grant No.~2023YFA1010201).}
\address{School of Mathematical Sciences\\
	University of Science and Technology of China\\
	Hefei 230026, P.R. China}
\email{tangquanyu@mail.ustc.edu.cn}

\author{Zuoqin Wang}
\thanks{Z. Wang is partially supported by the National Natural Science Foundation of China (Grant No.~12571064).}
\address{School of Mathematical Sciences\\
	University of Science and Technology of China\\
	Hefei 230026, P.R. China}
\email{wangzuoq@ustc.edu.cn}

\begin{document}
	\begin{abstract}
		We prove that, in all sufficiently high dimensions, the strict Dirichlet P\'olya inequality holds for every open set of finite positive measure.   
	\end{abstract}
	\maketitle

\medskip
\begingroup
\setlength{\fboxsep}{6pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\small
\textbf{Status of this version.}
This is a preliminary draft.
We have reviewed the overall argument and are currently
refining the exposition.
The main theorem and its corollary have been formalized in Lean~4.
We plan to post a revised version of this paper on arXiv.
\end{minipage}%
}\par
\endgroup
\medskip

	\section{Introduction}

	Let $\Om\subset\R^d$ be open with $0<|\Om|<\infty$. Denote by
	$\lambda_1\le\lambda_2\le\cdots$ the eigenvalues of the Dirichlet
	Laplacian $-\Delta_\Om^{\rm D}$, counted with multiplicity, and let
	$\omega_d$ be the volume of the unit ball in $\R^d$. Weyl's law
	\cite{Weyl} states that
	\[
	N(E):=\#\{j:\lambda_j\le E\}\sim W(E):=
	\frac{\omega_d}{(2\pi)^d}|\Om|E^{d/2}\qquad(E\to\infty).
	\]
	For a proof for arbitrary open sets of finite
	volume, see Friedlander \cite{F}.
	
	In its usual Dirichlet formulation, P\'olya's conjecture  \cite[pp.~51--53]{P54}
	asserts that the leading term in Weyl's law
	bounds the counting function from above at every positive energy,
	\begin{equation}\label{eq:DiriPoly}
	N(E)\le W(E)\quad(E>0).%,\qquad\text{or equivalently}\qquad \lambda_k\ge 4\pi^2\left(\frac{k}{\omega_d|\Om|}\right)^{2/d} 	\quad(k\ge1).
	\end{equation}
	We prove a strict inequality with a quantitative remainder in all
	sufficiently high dimensions.
	 
	Most proofs of the Dirichlet P\'olya inequality for all energies
	have relied on special geometric features of the domain. For example, P\'olya proved 
	the conjecture for planar tiling domains \cite{P}, while Jiang and Lin \cite{JL}  treated certain perforated domains obtained
	from strip-tiling domains. Filonov, Levitin,
	Polterovich and Sher proved it for Euclidean balls and planar sectors
	\cite{FLPS} and later for planar annuli \cite{FLPSA}.  Li \cite{Li}
	extended the annulus result to spherical shells in every dimension
	$d\ge2$. For products, Laptev
	\cite[Theorem~2.8]{L} showed that if one factor has dimension at least
	two and satisfies the conjecture, then its product with any domain of
	finite volume also satisfies it. In a separate work \cite{HTW_Riesz} we treat products with an interval   using Riesz means of order $1/2$. See also \cite{FL,FLP} for related results on Riesz means.  Under suitable boundary regularity assumptions, He and Wang
	\cite{HW} proved the conjecture for sufficiently thin products
	without assuming it for either factor. Liu and Zhang \cite{LZ} treated
	sufficiently thin neighborhoods of finite connected embedded
	polygonal graphs in the plane.

  	Recently, Tang and Wang \cite{TW} proved the strict Dirichlet P\'olya inequality for every bounded simply connected planar domain. 
  	In this paper we
  	prove that in all sufficiently high dimensions, the strict inequality  $N(E)<W(E)$ holds for
  	all $E>0$ on every open set of finite positive volume,  without any 
  	assumptions on geometry, topology or boundary regularity. We also
  	give a quantitative lower bound on the deficit $W(E)-N(E)$.
  	  
  	The Li--Yau inequality \cite{LY}, extended to open sets of finite
  	volume by interior exhaustion, gives   
	\[
	\lambda_k\ge\frac1k\sum_{j=1}^k\lambda_j
	\ge\frac{d}{d+2}\,4\pi^2\left(\frac{k}{\omega_d|\Om|}\right)^{2/d}.
	\]
	Although $d/(d+2)\to1$, passing to the counting function raises the
	reciprocal of this factor to the power $d/2$. Indeed, taking $k=N(E)$
	when $N(E)>0$ and using $\lambda_k\le E$ gives only
	\[
	N(E)\le(1+2/d)^{d/2}W(E),\qquad
	(1+2/d)^{d/2}\longrightarrow e\quad(d\to\infty).
	\]
	For every bounded Lipschitz domain $\Om$ in $d\ge2$ and every
	$0<\eps<1$, Jiang and Lin \cite{JL} gave an explicit threshold
	$E_\eps(\Om)$ such that
	\[
	k\le(1+\eps)W(\lambda_k)
	\qquad\text{whenever }\lambda_k>E_\eps(\Om).
	\]
	For every bounded open set in $d\ge3$, Gan, Jiang and Lin \cite[Corollary~1.2]{GJL}
	proved that $k\le W(\lambda_k)$ for infinitely many $k$.

	\subsection{Main result}
	
	For fixed $\Om$, Weyl's law rules out a bound $N(E)\le cW(E)$ with
	$c<1$ independent of $E$. We quantify the strict Dirichlet P\'olya inequality by comparing
	the relative deficit $1-N(E)/W(E)$ with the fraction of heat outside
	$\Om$ under free diffusion.

% In this paper we will obtain a factor strictly below 	one in high dimension by measuring the loss of heat under free diffusion.

\iffalse 	Another approach is to bound the Riesz means
	$\sum_{\lambda_j<E}(E-\lambda_j)^\gamma$ for $\gamma>0$. Frank and Larson \cite{FL}
	extended the sharp semiclassical bound to some orders $\gamma<1$
	on convex domains.  He, Tang and Wang proved  the sharp semiclassical bound for $\gamma<1/2$, and thus prove P\'olya conjecture for the products $[0,1] \times\Omega$ for all $\Omega$ \cite{HTW}.  Frank, Larson and Pfeiffer \cite{FLP} obtained
	quantitative improvements for $\gamma\ge1$ on sets of finite measure.
	Our aim is to control the count itself, including the jumps at eigenvalues.
\fi

	Let $\chi=\one_\Om$ and let $\Delta=\sum_{j=1}^d\partial_{x_j}^2$ be the
	nonpositive Laplacian on $\R^d$. Free diffusion from the initial
	temperature $\chi$ gives, at time $s>0$,
	\[
	u(s,x)=(e^{s\Delta}\chi)(x)
	=\frac{1}{(4\pi s)^{d/2}}\int_\Om e^{-|x-y|^2/(4s)}\dd y .
	\]
	Since the Gaussian kernel has mass one, the total heat is $|\Om|$.
	At time $d/(8E)$ the fraction outside $\Om$ is therefore
	\[
	\alpha_E:=\frac{1}{|\Om|}\int_{\R^d\setminus\Om}u(d/(8E),x)\dd x
	=1-\frac{\langle\chi,e^{d\Delta/(8E)}\chi\rangle_{L^2(\R^d)}}{|\Om|}.
	\]
    Note that $\alpha_E>0$ since the Gaussian is strictly positive. 
	\begin{theorem}\label{main}
		There are absolute constants $C,\gamma>0$ and an integer $d_0$ with
		$Cd_0^{-\gamma}<1$ such that for every $d\ge d_0$, every open set
		$\Om\subset\R^d$ of finite positive volume and every $E>0$,
		\begin{equation}\label{target}
			1-\frac{N(E)}{W(E)}\ge (1-Cd^{-\gamma})\,\alpha_E .
		\end{equation}
	\end{theorem}
	    
%	The overlap estimate in the proof below explains the choice of time.

\begin{corollary}[]\label{cor:strict}
	For $d$ and $\Om$ as in Theorem~\ref{main}, we have 
	\[
	N(E)<W(E)\quad(E>0),\qquad\text{or equivalently}\qquad
	\lambda_k>4\pi^2\left(\frac{k}{\omega_d|\Om|}\right)^{2/d}\quad(k\ge1).
	\]
\end{corollary} 

\begin{remark}
	\leavevmode 
\begin{enumerate}
	\item 
	\emph{Sharpness of the limiting coefficient.}
	For $0<E<\lambda_1$ we have $N(E)=0$, and the maximum of the heat
	kernel gives
	\[
	0\le 1-\alpha_E\le |\Om|\left(\frac{2E}{\pi d}\right)^{d/2}
	\longrightarrow 0\qquad(E\downarrow0).
	\]
	Thus for each $d\ge d_0$ and each such $\Om$,
	\[
	1-Cd^{-\gamma}\le
	\inf_{E>0}\frac{W(E)-N(E)}{\alpha_E W(E)}
	\le \lim_{E\downarrow0}\frac{W(E)-N(E)}{\alpha_E W(E)}=1 .
	\]
	\item 
	\emph{The high-energy remainder.}
	Let $\operatorname{Per}(\Om)$ denote the De Giorgi perimeter of $\Om$, possibly $+\infty$.
	The heat characterization of perimeter
	\cite[Theorems~3.3 and~3.4]{MPPP} gives
	\[
	\lim_{E\to\infty}\sqrt E\,|\Om|\alpha_E
	=\sqrt{\frac{d}{8\pi}}\,\operatorname{Per}(\Om).
	\]
	 Hence for each fixed $d\ge d_0$,
	\[
	\liminf_{E\to\infty}\frac{W(E)-N(E)}{E^{(d-1)/2}}
	\ge (1-Cd^{-\gamma})\frac{\omega_d}{(2\pi)^d}
	\sqrt{\frac{d}{8\pi}}\,\operatorname{Per}(\Om).
	\]
	In particular, the quotient tends to $+\infty$ if $\Om$ has infinite perimeter.
	\item 
	\emph{Quantitative bounds.} One may take $\gamma=1/1024$.
	The estimates \eqref{compare} and \eqref{transport} hold with $K=C(\log d)^C\Lambda^{25}$
	and $K=C(\log d)^C\Lambda^{29}$, respectively. Thus the error $K\rho$ in \eqref{close} is at most
	$C(\log d)^C\Lambda^{35}\rho$, which is $o(\Lambda^{-1/2})$ for $\Lambda=d^{1/512}$. 
	 \par\begin{samepage}\noindent By a separate argument, formalized in Lean~4, we obtain
	 \[
	  1-\frac{N(E)}{W(E)}\ge\frac{\alpha_E}{100}
	  \qquad(d\ge10^8,\ E>0)
	 \]
	 for every open set of finite positive volume in $\R^d$.%
	 \footnote{\url{https://github.com/QuanyuTang-alt/strict-dirichlet-polya-100m}}
	\par\end{samepage}
    \item 
    \emph{The Neumann analogue.} 
     We have also proved the strict Neumann P\'olya inequality
for bounded Lipschitz domains in sufficiently high dimensions.
The proof will be given in a companion paper~\cite{HTWhighN}.
A Lean~4 formalization is also available.%
\footnote{\url{https://github.com/QuanyuTang-alt/neumann-polya-high-dimensional-lipschitz}}
See also \cite{HJLW,TWN} for related results.
\end{enumerate}
\end{remark}

\subsection{Idea of the proof and organization}

Replacing $\Om$ by $\sqrt{2E/d}\,\Om$ reduces the problem from energy $E$ to energy
$d/2$. On large dilates of a fixed set, $\alpha_{d/2}$ tends to zero
by continuity of the heat flow at time zero, and $1-N(d/2)/W(d/2)$
tends to zero by Weyl's law. Thus even $W(d/2)/d$ can exceed the
entire remainder. We need errors small relative to $\alpha_{d/2}W(d/2)$.

Section~\ref{sec:trace} relates the heat loss to the counting function
by estimating the same trace difference in two ways. In Fourier space let $P$ project orthogonally onto the transforms of functions in
$L^2(\Om)$ extended by zero, and put $\T g=PgP|_{\ran P}$.
For $g(\xi)=f(d/2-|\xi|^2)$ with $f$ chosen in Section~2.1,
we compare squaring $g$ before and after compression,
\[
\Tr\T{g^2}-\Tr[(\T g)^2]=\HS{(I-P)gP}^2,\qquad
\Tr\T{g^2}=J W(d/2).
\]
By \eqref{layer}, this difference is the integral of the phase volume
minus the compressed count over levels $y$ with weight $2y$.

\emph{Lower bound.}
In Section~2.4, log concavity of $f$ and a radial
estimate give
\[
\int_{\R^d}g(\xi)g(\xi+v)\dd\xi
\le e^{-|v|^2/4}\int_{\R^d}g(\xi)^2\dd\xi .
\]
Since $P$ has kernel $\widehat\chi(\xi-\eta)$, this overlap enters
$\Tr[(\T g)^2]$ with weight $|\widehat\chi(v)|^2$.
The Gaussian is the Fourier multiplier of $e^{\Delta/4}$, so
Plancherel and \eqref{trace} give
\[
\Tr[(\T g)^2]\le (1-\alpha_{d/2})\Tr\T{g^2},\qquad
\Tr\T{g^2}-\Tr[(\T g)^2]\ge J\alpha_{d/2}W(d/2).
\]
Scaling back gives the heat time $d/(8E)$. Truncating the weight $2y$
replaces $J$ by $J-C\Lambda^{-1/2}$ in \eqref{lower}.

\emph{Upper bound.}
Dilating each relevant level sphere to radius $\sqrt{d/2}$ makes its
phase volume $W(d/2)$. By convexity of $f$, a tangent line and the
min--max principle then give the same lower bound $N(d/2)$ for each
dilated count (Section~3.1).

After averaging over nearby levels, we use translation invariance
of $P$ to undo the dilation (Section~2.5).
At level $\lambda$, \eqref{transport} introduces the ratio $m_d(\lambda)$
of the original to the dilated phase volume. Since the
truncated weight is bounded by $2\lambda$, the coefficient of
$W(d/2)-N(d/2)$ in \eqref{close} is at most
$\int_0^\infty 2\lambda\,m_d(\lambda)\dd\lambda=J$.
The same $J$ in both bounds accounts for the limiting coefficient
one in \eqref{target}.

\emph{From one level to an average.}
For each dilation the tangent bound holds at one level, whereas
\eqref{transport} requires a smooth average. Proposition~\ref{sharp}
bridges this gap even when the count jumps. Translating the whole
symbol leaves the count unchanged. Section~\ref{patch} therefore
moves the sphere past fixed cutoffs and exploits monotonicity on
each patch after subtracting the phase volume. Choosing directions
by \eqref{frame} gains a factor $1/d$ up to logarithms.

Recombining the patches introduces the index error in \eqref{split}.
Section~\ref{index} bounds it using two resolvents with the same
translation parameter. In Section~\ref{finish} the Gram identity
\eqref{sign} supplies the midpoint factor needed to apply \eqref{mid}.
This reduces the $TT^*$ estimate for the joint average
\eqref{doubleavg} to two successive one-dimensional Hilbert transforms.

\subsection*{Lean formalization}
We have formalized in Lean~4 the estimate in
Theorem~\ref{main} with $\gamma=1/1024$ and
the strict Dirichlet P\'olya inequality in
Corollary~\ref{cor:strict}.%
\footnote{\url{https://github.com/QuanyuTang-alt/dirichlet-polya-high-dimensions}}

\subsection*{Statement on AI usage}
We developed the proof of Theorem~\ref{main} through extended,
iterative discussions with GPT-5.5~Pro, GPT-5.6~Pro, and GPT-6~Pro.
GPT-6.3~Astra helped us simplify this and other proofs in the
present paper and prepare an initial draft of the manuscript.
Codex assisted with the Lean~4 formalizations.

\section{From a quadratic trace to the counting function}\label{sec:trace}

We retain $\Om$ and $\chi$ for the rescaled set and its indicator.
At energy $d/2$ the heat time is $1/4$. We use
\[
\widehat u(\xi)=\int_{\R^d}e^{-\ii x\cdot\xi}u(x)\dd x,\qquad
\db\xi=(2\pi)^{-d}\dd\xi,\qquad
w=\int_{|\xi|^2\le d/2}\db\xi=\frac{W(d/2)}{|\Om|}.
\]
All frequency norms use $\db\xi$. Since $|\Om|<\infty$, Fourier
restriction from $L^2(\Om)$ to any ball is Hilbert--Schmidt.
For $u\in H^1_0(\Om)$ extended by zero,
$\|\one_{\{|\xi|>R\}}\widehat u\|_2\le R^{-1}\|\nabla u\|_2$.
Thus $H^1_0(\Om)\hookrightarrow L^2(\Om)$ is compact even for unbounded $\Om$.

Recall that $P$ has kernel $\widehat\chi(\xi-\eta)$ and
$\T a=PaP|_{\ran P}$ for a bounded multiplier $a$.
Write $[A,B]=AB-BA$ and use $\|\cdot\|,\tn{\cdot},\HS{\cdot}$
for the operator, trace and Hilbert--Schmidt norms.
If $a$ is also integrable, Plancherel gives
$\HS{\sqrt{|a|}P}^2=|\Om|\int|a|\db\xi$.
Factoring $a$ through $\sqrt{|a|}$ gives the first line below.
The second follows by applying Plancherel to the heat formula for $\alpha_{d/2}$.
\begin{equation}\label{trace}
	\begin{aligned}
		\Tr\T a&=|\Om|\int a\db\xi,\qquad
		\tn{\T a}\le|\Om|\int|a|\db\xi,\\
		|\Om|\alpha_{d/2}&=\int(1-e^{-|v|^2/4})|\widehat\chi(v)|^2\db v .
	\end{aligned}
\end{equation}

\subsection{Choosing the profile}\label{sec:profile}

We need $f$ increasing and convex for the tangent comparison, and
log concave for the overlap bound. To control the tails in \eqref{lower}
we also need uniform bounds on the integrals of $f$ and $f^3$
against the radial density of $\db\xi/w$. For $x=d/2-|\xi|^2$ this density is
$(1-2x/d)_+^{d/2-1}\to e^{-x}$, where $x_\pm=\max(\pm x,0)$.
This suggests exponential rates above $1$ at $-\infty$ and below
$1/3$ at $+\infty$. We take
\[
f(x)=\frac{e^{x/4}}{1+16e^{-x}},\qquad
\frac1{f(x)}=e^{-x/4}+16e^{-5x/4}.
\]
The rates are $5/4$ and $1/4$. We choose $16$ to make $(\log f)'$ large
on $x\le0$ for the argument in Section~\ref{sec:quadratic}.
The formula for $1/f$ also gives \eqref{small}.
With $z=16/(16+e^x)$ we have
\[
q(x):=(\log f)'(x)=\tfrac14+z,\qquad
q'=-z(1-z),\qquad \frac{f''}f=2(z-\tfrac18)^2+\tfrac1{32}.
\]

To place the level $f(t)$ on $|\xi|^2=d/2$, set $s=|\xi|^2-d/2$ and
\[
c_t=1-2t/d,\qquad
g_t(\xi)=f(t-c_ts)=g_0(\sqrt{c_t}\,\xi),\qquad
M_t=\T{g_t}\qquad(t<d/2).
\]
For $y>0$ the frequency volume of $\{g_t\ge y\}$ is $w c_t^{-d/2}m_d(y)$,
where $m_d(y)=(1-2f^{-1}(y)/d)_+^{d/2}$. In particular
$m_d(f(t))=c_t^{d/2}$, so the phase volume at $f(t)$ is $W(d/2)$.

For compact self-adjoint $A$ put $n_y(A)=\Tr\one_{[y,\infty)}(A)$, $y>0$.
For a locally bounded Borel weight $h$ on $[0,\infty)$ let
$\psi(x)=\int_0^x h(y)\dd y$. Integrating over levels gives
\begin{equation}\label{layer}
	\D_t(h):=\Tr\big(\T{\psi(g_t)}-\psi(M_t)\big)
	=\int_0^\infty h(y)\big[W(d/2)c_t^{-d/2}m_d(y)-n_y(M_t)\big]\dd y .
\end{equation}
Both terms are absolutely integrable since $0\le M_t\le f(d/2)I$
and $\Tr M_t<\infty$ by \eqref{trace}. At $t=0$ the weight $h(y)=2y$
gives the trace difference in the introduction, with
\[
J=\frac1w\int g_0^2\db\xi=\int_0^\infty 2y\,m_d(y)\dd y .
\]

\subsection{Two estimates and the proof of the theorem}

Let $\Lambda$ be large. Positive absolute constants $c,C$ may change
from line to line. We write $A\asymp B$ if $cB\le A\le CB$, and $K$
for a bound of the form $C(\Lambda\log d)^C$, which may also vary.
Set
\[
\rho=d^{-1/13}\le\Lambda^{-2},\qquad
\calL=[1/\Lambda,\Lambda],\qquad
\cI=[2/\Lambda,\Lambda-1/\Lambda].
\]
Fix a nonnegative $\varphi\in C_c^\infty(-1,1)$ of integral one
and put $k_\lambda(y)=\rho^{-1}\varphi((y-\lambda)/\rho)$.
For $\lambda\in\cI$ this kernel is supported in $\calL$.

Proposition~\ref{sharp}, proved in Sections~\ref{patch}--\ref{finish},
compares a local average at the level $\lambda=f(t)$ with the Dirichlet
count. Lemma~\ref{smooth} transfers these averages to a single symbol
$g_0$ and bounds their weighted integral from below.

\begin{proposition}\label{sharp}
	For $\lambda\in\cI$ and $t=f^{-1}(\lambda)$,
	\begin{equation}\label{compare}
		\D_t(k_\lambda)\le W(d/2)-N(d/2)+K\rho\alpha_{d/2} W(d/2).
	\end{equation}
\end{proposition}

\begin{lemma}\label{smooth}
	We have $J\asymp1$. Let $h\in C^2(\R)$ be real and supported in
	$\calL$, and write $\|h\|_{C^2}=\max_{0\le j\le2}\|h^{(j)}\|_\infty$.
	Then
	\begin{equation}\label{transport}
		|c_t^{d/2}\D_t(h)-\D_0(h)|\le Kd^{-1/2}\|h\|_{C^2}\alpha_{d/2} W(d/2)
		\qquad(|t|\le8\log\Lambda).
	\end{equation}
	If also $|h'|\le2$ and $h'=2$ on $[4/\Lambda,\Lambda/2]$, then
	\begin{equation}\label{lower}
		\D_0(h)\ge (J-C\Lambda^{-1/2})\alpha_{d/2} W(d/2).
	\end{equation}
\end{lemma}

\begin{proof}[Deduction of Theorem~\ref{main}]
	For $\lambda=f(t)\in\cI$, $q\ge1/4$ and $f(0)=1/17$ give
	$|t|\le4|\log(17\lambda)|\le8\log\Lambda$. Thus
	$c_t^{d/2}=m_d(\lambda)\le e^{-t}\le K$.
	Since $d^{-1/2}\|k_\lambda\|_{C^2}\le Cd^{-1/2}\rho^{-3}\le C\rho$,
	multiplying \eqref{compare} by $m_d(\lambda)$ and using \eqref{transport} gives
	\[
	\D_0(k_\lambda)\le m_d(\lambda)\big(W(d/2)-N(d/2)\big)
	+K\rho\alpha_{d/2}W(d/2).
	\]
	To retain the slope $2$ on the central interval in \eqref{lower},
	write $\cI=[a,b]$ and smooth the tent function
	\[
	h_0(\lambda)=2\min\{(\lambda-a)_+,(b-\lambda)_+\},\qquad
	h(y)=\int_\cI h_0(\lambda)k_\lambda(y)\dd\lambda .
	\]
	By convolution, $\supp h\subset\calL$, $|h'|\le2$ and $h'=2$ on
	$[a+\rho,(a+b)/2-\rho]\supset[4/\Lambda,\Lambda/2]$,
	since $(a+b)/2=\Lambda/2+1/(2\Lambda)$.
	Integrating against $h_0$ and using \eqref{lower} and $\int h_0\le\Lambda^2$, we obtain
	\begin{equation}\label{close}
		(J-C\Lambda^{-1/2}-K\rho)\alpha_{d/2} W(d/2)
		\le \big(W(d/2)-N(d/2)\big)\int_\cI h_0(\lambda)m_d(\lambda)\dd\lambda .
	\end{equation}
	Take $\Lambda=d^\eta$ with $\eta>0$ small enough that $\rho\le\Lambda^{-2}$
	and $K\rho\le d^{-\eta/2}$ for large $d$. As $J\asymp1$, \eqref{close}
	first gives $W(d/2)>N(d/2)$. We may now bound the integral by $J$ using
	$h_0(\lambda)\le2\lambda$. Thus
	\[
	1-\frac{N(d/2)}{W(d/2)}
	\ge\left(1-\frac{C\Lambda^{-1/2}+K\rho}{J}\right)\alpha_{d/2}
	\ge(1-Cd^{-\eta/2})\alpha_{d/2}.
	\]
	Scaling back gives \eqref{target} with $\gamma=\eta/2$.
\end{proof}

\subsection{Moment and kernel estimates}

For $|t|\le8\log\Lambda$ we have $9/10\le c_t\le11/10$.
Using $f(x)\le\min(e^{x/4},e^{5x/4})$ on the two sides of $s=0$ gives
\[
g_0+g_0^3\le C\omega(s),\qquad g_t^2\le K\omega(s),\qquad
\omega(s)=e^{3s_-/4-9s_+/8}.
\]
The radial density of $\dd\mu=\omega(s)\db\xi/w$ satisfies
$\omega(s)(1+2s/d)_+^{d/2-1}\le\omega(s)e^{(1-2/d)s}\le Ce^{-c|s|}$.
Thus all fixed moments of $s$ are bounded uniformly. This proves
$J\asymp1$ in Lemma~\ref{smooth}, using $-1\le s\le0$ for the lower bound.

In any orthonormal frame write $\xi=(x,\xi')$, $x\in\R^k$,
$1\le k\le2(\log d)^2$. For $u=|\xi'|^2>0$ the density of $(x,u)$ under
$\db\xi/w$ is
\[
\frac{\Gamma(d/2+1)(2u/d)^{(d-k)/2-1}}{\pi^{k/2}(d/2)^{1+k/2}\Gamma((d-k)/2)}
\le\pi^{-k/2}e^{\theta_k(u-d/2)},\qquad \theta_k=1-(k+2)/d .
\]
We used the gamma recurrence, $\Gamma(r+1/2)\le\sqrt r\,\Gamma(r)$
by log convexity, and $\log(2u/d)\le2u/d-1$. On multiplying by
$\omega(s)$ and substituting $s=u+|x|^2-d/2$, we get
\[
\dd\mu_x\le\pi^{-k/2}e^{-\theta_k |x|^2}
\left(\int_\R\omega(s)e^{\theta_k s}\dd s\right)\dd x
\le C\pi^{-k/2}e^{-\theta_k |x|^2}\dd x .
\]
We use $k=1$ below and the full range in Section~\ref{patch}.

For bounded $a\in H^1(\R^d)$ put
$\dn a=w^{-1/2}(\|a\|_2+\sup_{|e|=1}\|\partial_e a\|_2)$,
where $\partial_e=e\cdot\nabla_\xi$. Then
\begin{align}
	\HS{[P,a]}^2
	&=\int\|a(\cdot+v)-a\|_2^2|\widehat\chi(v)|^2\db v
	\le C\alpha_{d/2} W(d/2)\,\dn a^2,\label{comm}\\
	(1+|v|^2)\int|a(\xi)a(\xi+v)|\db\xi
	&\le C\sup_{|e|=1}\|(1+|e\cdot\xi|^2)a\|_2^2 .\label{overlap}
\end{align}
For \eqref{comm} use the kernel of $P$,
$\|a(\cdot+v)-a\|_2\le2\sqrt w\min(1,|v|)\dn a$ and
$\min(1,|v|^2)\le C(1-e^{-|v|^2/4})$ in \eqref{trace}.
For \eqref{overlap} take $e=v/|v|$ if $v\ne0$, use
$|v|^2\le2(|e\cdot\xi|^2+|e\cdot(\xi+v)|^2)$ and apply Cauchy--Schwarz.

\subsection{The quadratic lower bound}\label{sec:quadratic}

\begin{proof}[Proof of \eqref{lower}]
	\emph{The full quadratic weight.}
	Set $g=g_0$ and $a=|v|^2/4$. The arguments of $f$ in $g(\xi)g(\xi+v)$ have mean $d/2-|\xi+v/2|^2-a$. Log concavity and radial integration about
	$-v/2$ give
	\[
	\frac1w\int g(\xi)g(\xi+v)\db\xi
	\le R(a):=\int_\R f(x-a)^2 b(x)^{d/2-1}\dd x,\qquad b(x)=(1-2x/d)_+ .
	\]
	We claim $R'+R\le0$. With $k=(f^2)'$, integration by parts for $R$
	and differentiation under the integral for $R'$ give
	\[
	R(a)=\int_\R k(x-a)b(x)^{d/2}\dd x,\qquad
	-\tfrac d2(R'+R)(a)=\int_\R x k(x-a)b(x)^{d/2-1}\dd x .
	\]
	Exponential decay at $-\infty$ justifies both steps.
	On $x\le0$, $z\ge16/17$ gives $(\log k)'=2q+q'/q\ge2q-(1-z)\ge9/4$.
	Together with $b(x)^{d/2-1}\le e^{-x}$ there and convexity of $f^2$, this yields
	\[
	k(x-a)b(x)^{d/2-1}\le k(-a)e^{5x/4}\quad(x\le0),\qquad
	k(x-a)\ge k(-a)\quad(x\ge0).
	\]
	Thus
	\[
	-\tfrac d2(R'+R)(a)\ge k(-a)
	\left(\int_0^{d/2}x b(x)^{d/2-1}\dd x-\int_0^\infty x e^{-5x/4}\dd x\right)
	=k(-a)\left(\frac d{d+2}-\frac{16}{25}\right)\ge0 .
	\]
	Hence $R(a)\le R(0)e^{-a}=Je^{-a}$. Using the kernel of $P$ and \eqref{trace}, we get
	\[
	\Tr(M_0^2)=\HS{\sqrt g\,P\sqrt g}^2
	=\int|\widehat\chi(v)|^2\left(\int g(\xi)g(\xi+v)\db\xi\right)\db v
	\le J(1-\alpha_{d/2})W(d/2).
	\]
	Subtracting from $\Tr\T{g^2}=JW(d/2)$ yields
	$\D_0(y\mapsto2y)\ge J\alpha_{d/2}W(d/2)$.
	
	\emph{The truncation error.}
	Put $\ell(y)=y^2-\psi(y)$. Then $0\le\ell''=2-h'\le4$ and
	$\ell''=0$ on $[4/\Lambda,\Lambda/2]$.
	The loss is the difference in Berezin's inequality \cite{B},
	\[
	\D_0(y\mapsto2y)-\D_0(h)=\Tr\big(\T{\ell(g)}-\ell(M_0)\big).
	\]
	Let $u$ be a unit eigenvector of $M_0$ with eigenvalue $x$.
	Integrating the tangent inequalities for $\ell$ at $x$ and $g(\xi)$
	against $|u(\xi)|^2\db\xi$ and using $(g-x)u=(I-P)gu$ gives
	\[
	0\le \langle u,\T{\ell(g)}u\rangle-\ell(x)
	\le \int(g-x)\ell'(g)|u|^2\db\xi
	=\langle(I-P)gu,(I-P)\ell'(g)u\rangle .
	\]
	Summing over an eigenbasis gives the bound
	$\HS{[P,g]}\,\HS{[P,\ell'(g)]}$ by Cauchy--Schwarz. As $\ell'(0)=0$,
	\[
	\ell'(y)+y\ell''(y)
	\le C\begin{cases}
		\min(y,4/\Lambda),&0\le y\le\Lambda/2,\\
		y,&y>\Lambda/2
	\end{cases}
	\le C\Lambda^{-1/2}(\sqrt y+y^{3/2}).
	\]
	By the chain rule, $|\partial_e g|\le3|e\cdot\xi|g$ and the moment bounds
	for $g+g^3$ imply $\dn g+\Lambda^{1/2}\dn{\ell'(g)}\le C$.
	Hence \eqref{comm} bounds the loss by
	$C\Lambda^{-1/2}\alpha_{d/2}W(d/2)$, proving \eqref{lower}.
\end{proof}

\subsection{From translations to dilations}\label{sec:dilations}

\begin{proof}[Proof of \eqref{transport}]
	The free trace in \eqref{layer} scales as $c_t^{-d/2}$, so
	$c_t\partial_t-1$ annihilates it. We apply this operator to the
	compressed trace, using $\xi\cdot\nabla_\xi=\sum_j\xi_j\partial_{\xi_j}$
	to reduce dilation to coordinate translations.
	
	\emph{The dilation derivative.}
	Write $g=g_t$ and $S=\sqrt g\,P\sqrt g$. For $T=P\sqrt g$ with target
	$\ran P$ we have $S=T^*T$ and $M_t=TT^*$, so $\Tr\psi(S)=\Tr\psi(M_t)$.
	For the multipliers $X_j=\xi_j$, $Y_j=\xi_j Q_t$ with $Q_t=c_t q(t-c_ts)$ we have
	\[
	\partial_{\xi_j}\sqrt g=-Y_j\sqrt g,\qquad
	d c_t\,\partial_t\sqrt g=-\xi\cdot\nabla_\xi\sqrt g
	=\sum_j X_jY_j\sqrt g .
	\]
	Under dilations and translations of $\sqrt g$, $T$ is differentiable in
	Hilbert--Schmidt norm by Gaussian decay and $\HS{aP}^2=|\Om|\int |a|^2\db\xi$.
	Thus $S$ is differentiable in trace norm and $X_jY_j S$ is trace class
	by the same factorization. We obtain
	\[
	\frac d2 c_t\,\partial_t\Tr\psi(S)
	=\frac d2 c_t\,\Tr\big(h(S)\partial_t S\big)
	=\sum_j\Tr X_jY_j S h(S).
	\]
	Here the second equality follows by the product rule in an eigenbasis of $S$.
	For the first, apply the Taylor bound for positive trace class $A,B$,
	\[
	\big|\Tr\big(\psi(B)-\psi(A)-h(A)(B-A)\big)\big|
	\le \tfrac12\|h'\|_\infty\HS{B-A}^2
	\]
	obtained by summing the scalar bound over their eigenbases with weights
	$|\langle u_a,v_b\rangle|^2$.
	
	\emph{The two commutators.}
	To compare $\Tr X_jY_j S h(S)$ with $\tfrac12\Tr\psi(S)$ we use
	\begin{equation}\label{mom}
		\sum_j\HS{[X_j,S]}^2\le K\alpha_{d/2}W(d/2),\qquad
		\sum_j\HS{[Y_j,S]}^2\le Kd\alpha_{d/2}W(d/2).
	\end{equation}
	For $A=(A_j)_{j=1}^d$ equal to $X$ or $Y$, the sum is
	\[
	\int|\widehat\chi(v)|^2\!
	\int|A(\xi+v)-A(\xi)|^2g(\xi+v)g(\xi)\db\xi\db v .
	\]
	For $A=X$ the squared difference is $|v|^2$, so \eqref{overlap}
	and the directional moments bound the inner integral by
	$Kw\min(1,|v|^2)$. For $A=Y$ use $|Q_t|+|\partial_s Q_t|\le C$.
	With $e=v/|v|$ for $v\ne0$, the change in $s$ is $2\xi\cdot v+|v|^2$.
	Thus
	\[
	|Y(\xi+v)-Y(\xi)|^2
	\le C|v|^2+C|\xi|^2\min(1,|v|^2)(1+|e\cdot\xi|^2).
	\]
	The first term is as before. For the second, Cauchy--Schwarz gives
	\[
	\int|\xi|^2(1+|e\cdot\xi|^2)g(\xi+v)g(\xi)\db\xi
	\le\|g\|_2\,\big\||\xi|^2(1+|e\cdot\xi|^2)g\big\|_2\le Kdw
	\]
	by $|\xi|^2=d/2+s$, $g^2\le K\omega(s)$ and the moment bounds.
	Now \eqref{trace} gives \eqref{mom}.
	
	\emph{The translation identity.}
	Fix $j$ and put $U_r u(\xi)=u(\xi+r e_j)$. We use $[X_j,U_r]=-rU_r$
	to introduce $X_j$ and differentiate the translation to recover $Y_j$.
	Since $U_r P U_r^*=P$, only the two factors $\sqrt g$ move. In Hilbert--Schmidt norm,
	\[
	\frac{[U_r,S]}r=\frac{U_r S U_r^*-S}{r}\,U_r
	\xrightarrow{r\to0} -(Y_jS+SY_j)
	\]
	by $\partial_{\xi_j}\sqrt g=-Y_j\sqrt g$ and strong continuity of $U_r^*$.
	
	Take an orthonormal eigenbasis $Su_a=x_a u_a$ and write
	$A_{ab}=\langle u_a,A u_b\rangle$ (linear in the second argument).
	All $x_a$ are positive. Indeed, $Su=0$ implies $P\sqrt g\,u=0$.
	The inverse Fourier transform of $\sqrt g\,u$ then vanishes on $\Om$.
	It is real analytic since $e^{R|\xi|}\sqrt g\,u\in L^1$ for every $R>0$,
	so it vanishes identically and $u=0$. Thus $u_a=x_a^{-1}\sqrt g\,P\sqrt g\,u_a$ lies in the domain
	of every polynomial weight.
	
	Write $b^{[1]}(x,y)=(b(x)-b(y))/(x-y)$ for $x\ne y$ and
	$b^{[1]}(x,x)=b'(x)$. Expanding $[X_j,U_r]$ and using
	$[U_r,S]_{ba}=(x_a-x_b)(U_r)_{ba}$ gives
	\[
	\begin{aligned}
		-r\Tr(U_r\psi(S))
		=\sum_{a,b}\big(\psi(x_a)-\psi(x_b)\big)(X_j)_{ab}(U_r)_{ba}
		=\sum_{a,b}\psi^{[1]}(x_a,x_b)(X_j)_{ab}[U_r,S]_{ba}.
	\end{aligned}
	\]
	Since $\psi=h=0$ below $1/\Lambda$, only pairs with
	$\max(x_a,x_b)\ge1/\Lambda$ contribute. These pairs lie in finitely many
	rows and columns, where the entries of $X_j$ are square summable by
	Parseval. Divide by $-r$ and let $r\to0$. By Cauchy--Schwarz and
	$|\psi^{[1]}|\le\|h\|_\infty$, the Hilbert--Schmidt limit above gives
	\[
	\Tr\psi(S)=\sum_{a,b}(x_a+x_b)\psi^{[1]}(x_a,x_b)(X_j)_{ab}(Y_j)_{ba}.
	\]
	
	\emph{The trapezoidal error.}
	Since $X_j,Y_j$ commute, averaging the two orders of multiplication gives
	\[
	\Tr X_jY_j S h(S)
	=\tfrac12\sum_{a,b}\big(x_a h(x_a)+x_b h(x_b)\big)(X_j)_{ab}(Y_j)_{ba}.
	\]
	Subtract this from $\tfrac12\Tr\psi(S)$. With $F(x)=x\psi(x)$ the
	coefficient difference is
	\[
	\frac{x+y}{2}\psi^{[1]}(x,y)-\frac{xh(x)+yh(y)}2
	=F^{[1]}(x,y)-\frac{F'(x)+F'(y)}2 .
	\]
	The trapezoidal rule for the mean of $F'$ bounds this by
	$\|F'''\|_\infty(x-y)^2/12$ in modulus.
	Each factor $x_b-x_a$ produces a commutator, since
	$[X_j,S]_{ab}=(x_b-x_a)(X_j)_{ab}$ and similarly for $Y_j$.
	Cauchy--Schwarz gives
	\begin{equation}\label{trap}
		\left|\tfrac12\Tr\psi(S)-\Tr X_jY_j S h(S)\right|
		\le C\|F'''\|_\infty\HS{[X_j,S]}\,\HS{[Y_j,S]} .
	\end{equation}
	Sum over $j$ and divide by $d/2$. By \eqref{mom} the sum of the
	products is at most $K\sqrt d\,\alpha_{d/2}W(d/2)$. Since
	$F'''(x)=3h'(x)+xh''(x)$ and $\supp h\subset\calL$, we obtain
	\[
	\big|(c_t\partial_t-1)\D_t(h)\big|
	=\big|(c_t\partial_t-1)\Tr\psi(S)\big|
	\le Kd^{-1/2}\|h\|_{C^2}\alpha_{d/2}W(d/2).
	\]
	Since $\partial_t(c_t^{d/2}\D_t(h))=c_t^{d/2-1}(c_t\partial_t-1)\D_t(h)$,
	integration from $0$ to $t$ gives \eqref{transport} using
	$|t|\le8\log\Lambda$ and $c_t^{d/2-1}\le K$.
\end{proof}
	
	\section{Local counts on a translated sphere}\label{patch}
	
	Fix $\lambda\in\cI$ and $t=f^{-1}(\lambda)$ as in Proposition~\ref{sharp}.
	For bounded integrable $b\ge0$ and $y>0$ define the relative count
	\[
	\calR(b,y)=n_y(\T b)-|\Om|\int\one_{\{b\ge y\}}\db\xi .
	\]
	By \eqref{layer}, $\D_t(k_\lambda)=-\int k_\lambda(y)\calR(g_t,y)\dd y$.
	The tangent bound is at $\lambda$, whereas this integral samples nearby
	levels. Translating $g_t$ alone leaves every jump unchanged, since
	$P$ commutes with translations and $\calR(g_t(\cdot+r),y)=\calR(g_t,y)$.
	We therefore move the sphere past fixed cutoffs.
	
	\subsection{Moving the level sphere}\label{sec:sphere}
	
	Take smooth cutoffs $\zeta,\vartheta$ in $|\xi|^2/d$ decreasing from
	one to zero on $[1,2]$ and $[1/32,1/8]$, respectively.
	The first bounds the frequencies. The second lets us vary the symbol
	near the origin, where all translation velocities can be small.
	For $|r|<1/100$ and $0\le x\le1$ put $s_r=|\xi+r|^2-d/2$ and
	$s_{r,x}=s_r+x\vartheta$. Then
	\begin{equation}\label{trial}
		\lambda-c_tf'(t)s_r\le Q:=\zeta f(t-c_t s_{r,x})\le g_t(\xi+r).
	\end{equation}
	The upper bound follows from monotonicity. The lower bound is the
	tangent inequality where $\zeta=1$ and $\vartheta=0$.
	Where $\zeta<1$ we have $s_r>d/4$ and $g_t(\xi+r)<1/\Lambda$.
	The tangent is then negative since $f'(t)\ge\lambda/4$.
	Where $\vartheta>0$, $s_r<-d/4$, so $Q\ge e^{cd}$ dominates both
	$\Lambda$ and the $O(d\Lambda)$ tangent. Here we used $|t|\le8\log\Lambda$.
	Thus $\{Q\ge y\}=\{g_t(\cdot+r)\ge y\}$ for all $y\in\calL$.
	
	For $u$ in the Dirichlet spectral subspace up to $d/2$, modulation
	gives $\widehat u(\cdot+r)\in\ran P$, and
	\[
	\int s_r|\widehat u(\xi+r)|^2\db\xi
	=\|\nabla u\|_2^2-\tfrac d2\|u\|_2^2\le0 .
	\]
	Hence \eqref{trial} and min--max give $n_\lambda(\T Q)\ge N(d/2)$.
	Since $\{Q\ge\lambda\}=\{s_r\le0\}$ and $\T Q\le\T{g_t(\cdot+r)}$,
	\[
	\calR(Q,\lambda)\ge N(d/2)-W(d/2),\qquad
	\calR(Q,y)\le\calR(g_t,y)\quad(y\in\calL).
	\]
	For any normalized positive average $\Av$ in $(r,x)$ it follows that
	\[
	\D_t(k_\lambda)\le W(d/2)-N(d/2)+
	\int k_\lambda(y)\Av\big[\calR(Q,\lambda)-\calR(Q,y)\big]\dd y .
	\]
	To prove \eqref{compare} it therefore suffices to choose one average satisfying
	\begin{equation}\label{goal}
		\big|\Av\big[\calR(Q,\lambda)-\calR(Q,y)\big]\big|
		\le K\rho\,\alpha_{d/2} W(d/2)\qquad (|y-\lambda|\le\rho).
	\end{equation}
	
	\subsection{Choosing the directions}
	
	For $v=\xi-\eta$ the kernel of $[P,\phi(e\cdot\xi)]$ is
	$(\phi(e\cdot\eta)-\phi(e\cdot\xi))\widehat\chi(v)$.
	For Lipschitz $\phi$ the squared difference is at most $C|e\cdot v|^2$.
	In Section~\ref{index} the weighted integral in $\xi$ contributes a factor
	$(1+|v|^2)^{-1}$ by \eqref{overlap}. Thus we order any orthonormal basis
	$e_1,\ldots,e_d$ by increasing values of
	\[
	I_j=\int\frac{|e_j\cdot v|^2}{1+|v|^2}|\widehat\chi(v)|^2\db v .
	\]
	Write $\xi_j=e_j\cdot\xi$, $r_j=e_j\cdot r$ and let $X$ project onto
	the first $L=\lceil(\log d)^2\rceil$ axes. The mean of the first $L$
	values is at most the full mean. Thus
	\begin{equation}\label{frame}
		\int\frac{|Xv|^2}{1+|v|^2}|\widehat\chi(v)|^2\db v
		=\sum_{j\le L}I_j\le\frac Ld\sum_{j=1}^d I_j
		\le\frac{CL}{d}|\Om|\alpha_{d/2}
	\end{equation}
	by $\sum_j|e_j\cdot v|^2=|v|^2$ and \eqref{trace}, since
	$|v|^2/(1+|v|^2)\le C(1-e^{-|v|^2/4})$.
	
	Fix $0\le\varpi\in C_c^\infty(0,1)$ of integral one. Let $\Av$ integrate
	in $x$ and $u=(u_1,\ldots,u_d)$ against $\varpi(x)\prod_j\varpi(u_j)$.
	For a sufficiently small absolute $\eps>0$ set
	\begin{equation}\label{shift}
		r=\eps\left(\frac1L\sum_{j\le L}u_j e_j+
		\frac1d\sum_{j>L}u_j e_j\right).
	\end{equation}
	Then $|r|\le\eps(L^{-1}+d^{-1})^{1/2}<1/100$.
	Off the exceptional set
	\[
	\calB=\{\max_{j\le L}\xi_j\le1/8\}
	\ \cup\ \{\max_{j\le L}|\xi_j|\ge L/32\},
	\]
	some $j\le L$ gives $\partial_{u_j}s_{r,x}=2\eps(\xi_j+r_j)/L\ge c/L$.
	Our choice of $L$ gives a gain of $1/d$ up to logarithms in \eqref{frame}
	and makes the factor $e^{-cL}$ from \eqref{mass} smaller than any power of $d^{-1}$.
	
	\emph{A common majorant.}
	With $s=|\xi|^2-d/2$ choose
	\[
	\Psi(\xi)=C\Lambda^C\exp\!\left(s_-/3-9s_+/8+C|X\xi|^2/L\right).
	\]
	For $|\xi|^2\le2d$, \eqref{shift} gives
	$|s_{r,x}-s|\le C(1+|X\xi|/\sqrt L)$ even when $|u_j|\le3$, as needed
	in Section~\ref{finish}. Thus $|t|\le8\log\Lambda$, $9/10\le c_t\le11/10$
	and $f(z)\le\min(e^{z/4},e^{5z/4})$ for real $z$ allow us to fix
	the constants so that $\Psi\ge\Lambda f(t-c_t s_{r,x})$ there.
	For every fixed $N\ge1$ and unit vector $e$,
	\begin{equation}\label{mass}
		\int(\Psi+\Psi^2)(1+|e\cdot\xi|^N)
		(1+e^{cL}\one_{\calB})\db\xi\le Kw .
	\end{equation}
	Indeed $\Psi+\Psi^2\le K\omega(s)e^{C|X\xi|^2/L}$.
	By the marginal bound of Section~\ref{sec:trace}, for fixed $A>0$,
	$\int e^{A|X\xi|^2/L}\dd\mu\le C(\theta_L-A/L)^{-L/2}\le C_A$ and
	\[
	\mu(\calB)\le C\left(\pi^{-1/2}\int_{-\infty}^{1/8}
	e^{-\theta_L a^2}\dd a\right)^L+CLe^{-cL^2}\le Ce^{-cL}.
	\]
	The base of the $L$th power tends to a number below one.
	Now apply H\"older with the moments of $e\cdot\xi$, decreasing $c$.
	
	\subsection{An exact splitting}
	
	Since $\partial_{r_j}s_r=2(\xi_j+r_j)$ changes sign, we use patches
	where a signed velocity stays positive. An imaginary shift then moves
	the symbol into the lower half-plane by \eqref{sector}.
	Compressed counts need not add under a partition of unity, so we use rotations.
	
	\emph{Patches.}
	Use $m=3L+2d$ linear forms $\ell_i$ in the order
	\[
	(\pm\xi_j/L)_{j\le L},\qquad(\xi_j)_{j\le L},\qquad
	(\pm\xi_j)_{j\le d}.
	\]
	The first group removes large coordinates. The middle group
	$\mathcal J=\{2L+1,\ldots,3L\}$ uses the selected directions.
	The last covers the remainder away from the origin.
	Take smooth $[0,1]$-valued functions $G,H$, with $G$ decreasing
	from one to zero on $[1/16,1/8]$ and $H$ increasing from zero to one
	on $[1/32,1/20]$. Starting with $p_0=1$, set
	\[
	p_i=p_{i-1}G(\ell_i),\qquad b_i=p_{i-1}H(\ell_i),\qquad
	a_i=p_iH(\ell_i)\quad(1\le i\le m),\qquad b_0=p_m .
	\]
	We retain $p_i$ for the next step and record the overlap in $a_i=b_iG(\ell_i)$.
	Patch $i$ is $\{b_i\zeta>0\}$. For $i>0$ it contains $\{a_i\zeta>0\}$
	and satisfies $\ell_i>1/32$.
	On the middle patches $\max_{j\le L}|\xi_j|\le L/8$.
	All other patches lie in $\calB$, since the first group requires some
	$|\xi_j|>L/32$ and $p_{3L}>0$ requires $\xi_j<1/8$ for all $j\le L$.
	Finally $b_0>0$ implies $|\xi|^2\le d/64$, so $\vartheta=1$ there.
	
	\emph{Exchanging the cutoffs.}
	On $m+1$ copies of frequency space let $O_i$ rotate copies $0,i$
	through $\theta(\ell_i)$ and fix the others. Take a common smooth
	$\theta$ increasing from zero to $\pi/2$ on $[1/20,1/16]$. On this pair
	\[
	O_i\diag(p_{i-1},a_i)O_i^*=\diag(p_i,b_i).
	\]
	Below the interval $G=1$ gives $p_i=p_{i-1}$ and $a_i=b_i$.
	Above it $H=1$ gives $b_i=p_{i-1}$ and $a_i=p_i$.
	During the rotation $G=H=1$, so the two entries coincide. Iterating gives
	\[
	O\diag(1,a_1,\ldots,a_m)O^*=\diag(b_0,\ldots,b_m),\qquad O=O_m\cdots O_1.
	\]
	Pointwise permutation preserves the phase counts after multiplication by $Q$.
	The compressed counts can change because $O$ need not commute with $P$.
	
	\emph{The index error.} To separate the cutoffs from the moving symbol, put
	\[
	S_0=\bigoplus_{i=0}^m\sqrt\Psi P\sqrt\Psi,\qquad
	J_b=\diag\big(\sqrt{b_i\zeta}\big)_{i=0}^m .
	\]
	On $\cH=\bigoplus_{i=0}^m L^2(\{b_i\zeta>0\},\db\xi)$, identified
	with a subspace by zero extension, set
	\[
	S=J_b S_0 J_b,\qquad D=J_b(OS_0O^*-S_0)J_b .
	\]
	Both are independent of $x,u,y$ and trace class by \eqref{mass}.
	Write $\ind(T)=\rank\one_{(-\infty,0]}(T)$ for self-adjoint $T$
	when finite. For $y\in\calL$ set
	\begin{equation}\label{delta}
		\cA=\frac{y\Psi}{f(t-c_t s_{r,x})},\qquad
		\mathcal E_y=\ind(\cA-S-D)-\ind(\cA-S).
	\end{equation}
	Since $I\le\cA$ and $\cA$ is bounded for fixed $d$, congruence by
	$\cA^{-1/2}$ reduces both indices to counts at one. Extend the compact
	parts by zero. As $\cA^{-1/2}J_b\sqrt\Psi=\diag(\sqrt{b_iQ/y})$,
	conjugating the perturbed part by $O^*$ replaces $(b_i)_{i=0}^m$ by
	$(1,a_1,\ldots,a_m)$. Thus $n_y(\sqrt bP\sqrt b)=n_y(\T b)$ gives
	\[
	\ind(\cA-S)=\sum_{i=0}^m n_y(\T{b_iQ}),\qquad
	\ind(\cA-S-D)=n_y(\T Q)+\sum_{i=1}^m n_y(\T{a_iQ}).
	\]
	Subtracting the matching phase volumes yields
	\begin{equation}\label{split}
		\calR(Q,y)=\calR(b_0Q,y)+
		\sum_{i=1}^m\big(\calR(b_iQ,y)-\calR(a_iQ,y)\big)+\mathcal E_y .
	\end{equation}
	
	\subsection{Averaging on a patch}
	
	Take $b=b_0$ for $i=0$ and $b\in\{a_i,b_i\}$ for $i>0$.
	All terms in \eqref{split} use the same average. Only the variable $v$
	integrated first depends on the patch. For $i>0$ let $j,\sigma$ be
	the coordinate and sign of $\ell_i$.
	\[
	\begin{array}{c|c|c|c}
		& v & \partial_v s_{r,x}\ \text{on }\{b\zeta>0\} & \kappa_i\\ \hline
		i=0 & 32x & 1/32 & 1\\
		i\in\mathcal J & u_j & 2\eps(\xi_j+r_j)/L &1\\
		i>0,\ i\notin\mathcal J & \sigma d r_j/\eps
		&2\eps\sigma(\xi_j+r_j)/d &d
	\end{array}
	\]
	This choice keeps the velocity positive and small enough for complex translation.
	The mass bound \eqref{mass} offsets the loss $\kappa_i$ from slower motion.
	
	\begin{lemma}\label{local}
		For $M=bQ$ on patch $i$ and $y,y'\in\calL$,
		\[
		\big|\Av\big[\calR(M,y)-\calR(M,y')\big]\big|
		\le K\kappa_i^{-1}|y-y'|\alpha_{d/2}W(d/2).
		\]
	\end{lemma}
	
	\begin{proof}
		\emph{From counts to resolvents.} Assume $y<y'$. For $s\in[y,y']$ and $0<\delta<1/(4\Lambda)$ put
		\[
		z_s=s-\delta+\ii\delta^2,\qquad
		F_z(v)=\Tr\big((z-\T M)^{-1}-\T{(z-M)^{-1}}\big).
		\]
		Subtracting $z^{-1}I$ from both terms makes each trace class by
		\eqref{trace} and the resolvent identity. For $a\ge0$,
		\[
		-\frac1\pi\im\int_y^{y'}\left(\frac1{z_s-a}-\frac1{z_s}\right)\dd s
		=\frac1\pi\left[\arctan\frac{s-a-\delta}{\delta^2}
		-\arctan\frac{s-\delta}{\delta^2}\right]_y^{y'}
		\xrightarrow{\delta\downarrow0}\one_{[y,y')}(a).
		\]
		Since $\delta^2=o(\delta)$, shifting to the left includes $y$ and excludes $y'$.
		The left side has modulus at most one, and combining the fractions
		bounds it by $Ka$ for $a\le1/(4\Lambda)$. Since
		$\Tr\T M=|\Om|\int M\db\xi\le KW(d/2)$ by \eqref{mass},
		dominated convergence in the spectral sum, phase integral and average gives
		\[
		\Av\big[\calR(M,y)-\calR(M,y')\big]
		=-\frac1\pi\lim_{\delta\downarrow0}\int_y^{y'}\im\Av F_{z_s}\dd s .
		\]
		
		\emph{Averaging before taking absolute values.}
		We need a bound on $\Av F_{z_s}$ uniform in $s,\delta$.
		Fix the other parameters and write $\Av_v F=\int F(v)\varpi_v(v)\dd v$.
		Since $v$ is $x$ or $u_j$ multiplied by a constant of modulus at least one,
		$\|\varpi_v^{(k)}\|_1\le C$ for $k\le4$.
		For $F$ holomorphic above $\supp\varpi_v$ up to height one and continuous
		on the real axis,
		\begin{equation}\label{avg}
			|F(v+\ii\tau)|\le A\tau^{-3}\quad(0<\tau\le1)
			\quad\Longrightarrow\quad |\Av_v F|\le CA .
		\end{equation}
		For $I(\tau)=\Av_v F(v+\ii\tau)$, holomorphy and integration by parts give
		$I^{(k)}(\tau)=(-\ii)^k\int F(v+\ii\tau)\varpi_v^{(k)}(v)\dd v$.
		Thus even $I^{(4)}$ is $O(A\tau^{-3})$. Taylor's formula from $1$ to
		$\beta\in(0,1)$ supplies the compensating cubic factor as $\beta\downarrow0$,
		\[
		|I(0)|\le\sum_{k=0}^3\frac{|I^{(k)}(1)|}{k!}
		+\frac16\int_0^1\tau^3|I^{(4)}(\tau)|\dd\tau\le CA .
		\]
		
		\emph{Using the velocity.}
		For $i>0$ we have $\sigma\xi_j>1/32$ on the patch,
		$|\xi_j|\le L/8$ on middle patches and $|\xi|\le\sqrt{2d}$ on all patches.
		With dots denoting $\partial_v$, polynomial continuation gives
		\[
		\frac{c}{L\kappa_i}\le\dot s_{r,x}\le1/32,\qquad
		s_{r,x}(v+\ii\tau)=s_{r,x}(v)-\tau^2|\dot r|^2+\ii\tau\dot s_{r,x}.
		\]
		Let $M_\tau$ be the continuation of $M$, zero off the patch.
		Since $q=(\log f)'$ satisfies $\re q\ge1/4$ and $|q|\le2$ on
		$|\im z|\le1/8$, we have for $0<\tau\le1$
		\begin{equation}\label{sector}
			|M_\tau|\asymp M,\qquad
			\frac{c\tau}{L\kappa_i}\le-\arg M_\tau\le1/4
			\quad(b\zeta>0).
		\end{equation}
		Indeed the real shift is bounded and $-\arg M_\tau$ is the integral of
		$\re q$ along a vertical segment of length $c_t\tau\dot s_{r,x}$.
		For $b=b_i$ the continuation of $\cA$ on copy $i$ has the opposite argument.
		
		\emph{Phase subtraction.}
		Let $z=z_s$, $C_z=(z-\T{M_\tau})^{-1}$ and $R_z=(z-M_\tau)^{-1}$.
		By \eqref{sector} the numerical ranges of $M_\tau$ and $\T{M_\tau}$
		lie in a sector at distance at least $c\tau\re z/(L\kappa_i)$ from $z$.
		Thus $\|C_z\|+\|R_z\|\le K\kappa_i/\tau$ since $\re z\ge1/(2\Lambda)$.
		Subtracting the phase term produces two off-diagonal factors,
		\[
		C_z-\T{R_z}=-PR_z(I-P)M_\tau P C_z,\qquad
		[P,R_z]=R_z[P,M_\tau]R_z .
		\]
		The fixed compact support and analyticity of $f$ in the strip give
		holomorphy of $M_\tau$ in $L^\infty\cap L^2$ as a function of $v+\ii\tau$.
		Thus $[P,M_\tau]$ is holomorphic in Hilbert--Schmidt norm by \eqref{trace}.
		The identities above give holomorphy of $F_z$ and, by \eqref{comm},
		\[
		|F_z(v+\ii\tau)|\le\|C_z\|\|R_z\|^2\HS{[P,M_\tau]}^2
		\le K\tau^{-3}\kappa_i^3\,\dn{M_\tau}^2\alpha_{d/2} W(d/2).
		\]
		
		Since $q$ is bounded, the continued $f$ and its frequency derivative
		$\partial_e f$ are bounded by $C\Psi$ and $C\Psi(1+|e\cdot\xi|)$ for $|e|=1$.
		The product $b\zeta$ has $O(L)$ factors for $i\in\mathcal J$ and $O(d)$
		otherwise, each with bounded derivative. By \eqref{mass},
		$\dn{M_\tau}\le KL$ for $i\in\mathcal J$ and $\dn{M_\tau}\le Kd e^{-cL}$ otherwise.
		Thus in both cases \eqref{avg} gives the implication
		\[
		\kappa_i^3\dn{M_\tau}^2\le K\kappa_i^{-1}
		\quad\Longrightarrow\quad
		|\Av_v F_z|\le K\kappa_i^{-1}\alpha_{d/2} W(d/2).
		\]
		Averaging in the remaining parameters and integrating over $[y,y']$ proves the lemma.
	\end{proof}
	
	Since $\sum_{i=0}^m\kappa_i^{-1}=1+L+(2L+2d)/d\le K$,
	Lemma~\ref{local} and \eqref{split} give, for $|y-\lambda|\le\rho$,
	\[
	\big|\Av\big[\calR(Q,\lambda)-\calR(Q,y)\big]\big|
	\le K\rho\alpha_{d/2} W(d/2)+\Av|\mathcal E_\lambda|+\Av|\mathcal E_y|.
	\]
	It remains to prove in Sections~\ref{index}--\ref{finish} that
	\begin{equation}\label{cost}
		\Av|\mathcal E_y|\le K\rho\alpha_{d/2} W(d/2)\qquad(y\in\calL).
	\end{equation}
	This will give \eqref{goal} and complete the proof of Proposition~\ref{sharp}.
	\section{The change of index}\label{index}
	
	To prove \eqref{cost} we normalize the perturbation in \eqref{delta}.
	We count all eigenvalues near zero and use the spectral gap on the
	remaining subspaces. For a positive trace class operator $B$ and $0<\delta<1/2$ put
	\[
	B_\delta=B+\delta I,\qquad
	G_\nu=-\im(\cA-S+\ii\nu B_\delta)^{-1}\quad(\nu>0),\qquad
	\im R=(R-R^*)/(2\ii).
	\]
	
	\begin{lemma}\label{indexlemma}
		Let $0<a\le1$ and $D=F+D_*$ with $F=F^*$, $\pm D\le B$ and
		$\pm F\le(a/2)B$. Then
		\begin{equation}\label{change}
			|\mathcal E_y|\le4a\Tr[(B+\delta S)G_a]
			+\frac{100}{a^2}\Tr(G_1D_*G_1D_*^*).
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		Set $C_\delta=B_\delta^{-1/2}$, $M=C_\delta(\cA-S)C_\delta$ and
		$D'=C_\delta D C_\delta$. Then $\|D'\|\le1$ and
		$\|C_\delta F C_\delta\|\le a/2$. Invertible congruence preserves the
		maximal dimension of a nonpositive subspace. Thus
		\[
		\mathcal E_y=\ind(M-D')-\ind(M),\qquad
		G_\nu=C_\delta\,\frac{\nu}{M^2+\nu^2}\,C_\delta .
		\]
		
		\emph{Near zero.} Put $P_0=\one_{[-a,a]}(M)$ and
		$P_\sigma=\one_{(a,\infty)}(\sigma M)$ for $\sigma=\pm1$.
		The trace class weight $H=C_\delta(B+\delta S)C_\delta$ satisfies
		$H+\delta M=C_\delta(B+\delta\cA)C_\delta\ge I$ since $\cA\ge I$.
		On $\ran(P_-+P_0)$ we thus have $H\ge(1-\delta a)I\ge I/2$
		in quadratic forms, so this subspace is finite dimensional. Hence
		\[
		\Tr[(B+\delta S)G_a]=\Tr\!\left(H\frac a{M^2+a^2}\right)
		\ge\frac{\Tr(P_0HP_0)}{2a}\ge\frac{\rank P_0}{4a}.
		\]
		
		\emph{Away from zero.} Compress $\sigma(M-D')$ to $\ran P_\sigma$
		and let $Q=Q_\sigma$ be its nonpositive spectral projection.
		Then $\sigma QD'Q\ge\sigma QMQ\ge aQ$, so $r_\sigma=\rank Q$ is finite
		by compactness of $D'$. On $\ran(P_\sigma-Q_\sigma)$ the form of
		$M-D'$ has strict sign $\sigma$. Taking the dimension for $\sigma=-1$
		and the codimension for $\sigma=1$ gives
		\[
		\rank P_- -r_-\le\ind(M-D')\le\rank P_-+\rank P_0+r_+,\qquad
		|\mathcal E_y|\le\rank P_0+\max_\sigma r_\sigma .
		\]
		
		The normalized $F$ accounts for at most half the gap. The compression
		on $\ran Q$ has spectrum in $[-1,0]$ since $\|D'\|\le1$.
		Using $MP_\sigma=P_\sigma M$, we obtain
		\[
		\sigma QC_\delta D_*C_\delta Q\ge(a/2)Q,\qquad
		\|MQ\|\le\|P_\sigma(M-D')Q\|+\|D'Q\|\le2 .
		\]
		We square the first bound to estimate $r_\sigma$. The second allows
		a resolvent on each side of $D_*$. Indeed, with
		\[
		U=(M+\ii I)^{-1}C_\delta=B_\delta^{1/2}(\cA-S+\ii B_\delta)^{-1},
		\qquad U^*U=G_1,
		\]
		we have $QC_\delta D_*C_\delta Q=Q(M+\ii I)UD_*U^*(M-\ii I)Q$.
		Since $\|(M-\ii I)Q\|^2\le5$,
		\[
		\frac{a^2 r_\sigma}{4}
		\le\HS{QC_\delta D_*C_\delta Q}^2
		\le25\HS{U D_* U^*}^2
		=25\Tr(G_1D_*G_1D_*^*).\qedhere
		\]
	\end{proof}
	
	\subsection{The two averages}
	
	Both factors $G_1$ in \eqref{change} share a translation, so we average
	them together. Let $\Pi$ project onto the middle copies $\mathcal J$.
	For a block operator $R=(R_{ij})$ put
	\[
	\|R\|_*=\sum_{i,j=0}^m(\kappa_i+\kappa_j)\tn{R_{ij}},\qquad
	\sigma_X(v)=\min(1,|Xv|).
	\]
	Here $\kappa_i$ is as in Section~\ref{patch}. Extend kernels by zero and write $|Z(\xi,\eta)|^2=\sum_{i,j}|Z_{ij}(\xi,\eta)|^2$.
	Fixed means independent of $x,u$. Section~\ref{finish} proves the following.
	
	\begin{proposition}\label{global}
		Given a fixed block diagonal trace class $B_0\ge0$, there exists a fixed
		block diagonal $B\ge B_0$ with $\|B\|_*\le K(\alpha_{d/2} W(d/2)+\|B_0\|_*)$ such that
		\begin{equation}\label{doubleavg}
			\Av\Tr(G_1 ZG_1Z^*)\le K\|Z\|_X^2,\qquad
			\|Z\|_X^2:=\iint\frac{|Z(\xi,\eta)|^2}{\sigma_X(\xi-\eta)^{10}}\db\xi\db\eta
		\end{equation}
		for every fixed Hilbert--Schmidt $Z=\Pi Z\Pi$. The same $B$ works for
		all $y\in\calL$ and $0<\delta<1/2$. Moreover, for $\nu>0$,
		\begin{equation}\label{linear}
			\Av\Tr[(B+\delta S)G_\nu]\le K\|B+\delta S\|_* .
		\end{equation}
	\end{proposition}
	
	For any fixed self-adjoint trace class $D_*=\Pi D_*\Pi$ put $F=D-D_*$.
	To apply Lemma~\ref{indexlemma} with $a=\rho$, choose
	\[
	B_0=\mathcal M(D)+2\rho^{-1}\mathcal M(F),\qquad
	\mathcal M(R)=\bigoplus_i\sum_j |R_{ji}|,\qquad |T|=(T^*T)^{1/2}.
	\]
	For $R=R^*$ we have $\|\mathcal M(R)\|_*=\|R\|_*$ by symmetry, and
	$\pm R\le\mathcal M(R)$ by summing the polar decomposition bound
	\[
	2|\langle R_{ij}x_j,x_i\rangle|
	\le\langle|R_{ij}|x_j,x_j\rangle+\langle|R_{ji}|x_i,x_i\rangle .
	\]
	Use $B\ge B_0$ from Proposition~\ref{global} in \eqref{change} and apply
	\eqref{doubleavg}--\eqref{linear}. Since $\mathcal E_y$ is independent of
	$\delta$ and $\|S\|_*<\infty$, letting $\delta\downarrow0$ in the bound gives
	\[
	\Av|\mathcal E_y|\le K\left[
	\rho\big(\alpha_{d/2} W(d/2)+\|D\|_*\big)+\|F\|_*+\rho^{-2}\|D_*\|_X^2\right].
	\]
	We put in $F$ the exceptional blocks excluded by \eqref{doubleavg} and the
	part near its singular set $X(\xi-\eta)=0$. Both must gain $\rho$ in $\|\cdot\|_*$.
	
	\subsection{Heat flow and commutators}
	
	For an orthogonal projection $Y$ on $\R^d$ let $K_b^Y$ have Fourier
	multiplier $e^{-b^2|Yv|^2}$, $b>0$. For $e\in\ran Y$, $|e|\le1$, write
	$\partial_e=e\cdot\nabla_x$. We claim
	\begin{equation}\label{heat}
		\|\chi-K_b^Y\chi\|_1+b\|\partial_e K_b^Y\chi\|_1
		\le C\int\min(1,b^2|Yv|^2)|\widehat\chi(v)|^2\db v .
	\end{equation}
	The first term is $2\langle\chi,\chi-K_b^Y\chi\rangle$ by mass conservation
	and $0\le K_b^Y\chi\le1$. For the second take $|e|=1$.
	Heat flow in $\ran Y\cap e^\perp$ contracts $L^1$.
	The one-dimensional heat kernel $h_b$ at time $b^2$ satisfies
	$\int h_b'=0$ and $b|h_b'|\le Ch_{\sqrt2 b}$. Thus
	\[
	b\|\partial_e K_b^Y\chi\|_1
	\le C\int h_{\sqrt2 b}(s)\|\chi(\cdot-se)-\chi\|_1\dd s
	=2C\int(1-e^{-2b^2|e\cdot v|^2})|\widehat\chi(v)|^2\db v ,
	\]
	by $\|\chi(\cdot-se)-\chi\|_1=\|\chi(\cdot-se)-\chi\|_2^2$ and Plancherel.
	In \eqref{heat} the right side is $O(|\Om|\alpha_{d/2})$ for $(Y,b)=(I,1)$
	by \eqref{trace}. For $(X,1/\rho)$ use \eqref{trace} on $|v|>1$ and
	\eqref{frame} on $|v|\le1$, since $L/(d\rho^2)\le1$.
	
	\emph{Trace norms.}
	For $h\in L^1(\R^d)$ let $\mathcal S(h)$ have kernel
	$\sqrt{\Psi(\xi)\Psi(\eta)}\,\widehat h(\xi-\eta)$.
	Integrating rank-one kernels with vectors $\sqrt\Psi e^{-\ii x\cdot\xi}$ gives
	$\tn{a\mathcal S(h)b}\le\|h\|_1\|a\sqrt\Psi\|_2\|b\sqrt\Psi\|_2$
	for bounded multipliers $a,b$.
	For $a[\phi(e\cdot\xi),\mathcal S(h)]b$ we can replace $\|h\|_1$ by
	$C\|\widehat{\phi'}\|_{\rm TV}\|\partial_e h\|_1$ if $\partial_e h\in L^1$,
	$\phi$ is bounded and $C^1$, and $\widehat{\phi'}$ is a measure of finite total variation.
	Indeed, for $v=\xi-\eta$,
	\[
	(\phi(e\cdot\xi)-\phi(e\cdot\eta))\widehat h(v)
	=-\ii\widehat{\partial_e h}(v)
	\int_0^1\phi'\big(e\cdot(\eta+tv)\big)\dd t .
	\]
	Fourier inversion of $\phi'$ gives separate unitary multipliers in $\xi$ and $\eta$.
	Use the rank-one bound on $\chi-K_1^I\chi$ and the derivative bound
	on $K_1^I\chi$. By \eqref{heat}, for $|e|\le1$,
	\begin{equation}\label{single}
		\tn{a[\phi(e\cdot\xi),\mathcal S(\chi)]b}
		\le C(\|\phi\|_\infty+\|\widehat{\phi'}\|_{\rm TV})|\Om|\alpha_{d/2}
		\|a\sqrt\Psi\|_2\|b\sqrt\Psi\|_2 .
	\end{equation}
	
	\emph{The heat cutoff.} Replace $\widehat\chi(v)$ in the kernel of $D$ by $\widehat h(v)$ to obtain
	\[
	D(h)(\xi,\eta)=\sqrt{\Psi(\xi)\Psi(\eta)}\,\widehat h(v)
	J_b(\xi)(O(\xi)-O(\eta))O(\eta)^*J_b(\eta).
	\]
	Taking $b=1/\rho$ in \eqref{heat} gains $\rho$ on the derivative.
	Each heat difference vanishes to second order at $Xv=0$.
	Three supply the five powers needed before squaring in \eqref{doubleavg},
	leaving the factor $|Xv|$ from the rotations for \eqref{frame}.
	
	\begin{lemma}\label{sizelemma}
		Put $T=K_{1/\rho}^X$, $\chi_*=(I-T)^3\chi$,
		$D_*=\Pi D(\chi_*)\Pi$ and $F=D-D_*$. Then
		\begin{equation}\label{size}
			\|D\|_*+\rho^{-1}\|F\|_*\le K\alpha_{d/2} W(d/2),\qquad
			\|D_*\|_X^2\le\frac{K\alpha_{d/2} W(d/2)}{d\rho^{10}} .
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		Since $\chi_*$ is real and integrable, $D_*$ is self-adjoint and trace class
		by the rank-one representation. Write $O_{>k}=O_m\cdots O_{k+1}$,
		$O_{\ge k}=O_{>k}O_k$. Telescoping gives
		\[
		(O(\xi)-O(\eta))O(\eta)^*
		=\sum_{k=1}^m O_{>k}(\xi)
		\big(O_k(\xi)-O_k(\eta)\big) O_{\ge k}(\eta)^* .
		\]
		Only $k\le3L$ contribute to the middle rows, since later rotations fix them.
		Each difference has at most four nonzero entries
		$\phi(\ell_k(\xi))-\phi(\ell_k(\eta))$ with $\phi'\in C_c^\infty$.
		
		\emph{Trace norms.} Write $F=(D-\Pi D\Pi)+\Pi D(\chi-\chi_*)\Pi$.
		Since rotation entries have modulus at most one, \eqref{single} bounds
		each term of $D_{ij}$ in trace norm by
		$C|\Om|\alpha_{d/2}\|\sqrt{b_i\zeta\Psi}\|_2\|\sqrt{b_j\zeta\Psi}\|_2$.
		By \eqref{mass} this is at most $K\alpha_{d/2}W(d/2)$, with an extra
		$e^{-cL}$ unless $i,j\in\mathcal J$. There are $O(L^3)$ middle terms
		of weight two and $O(d^3)$ others of weight at most $2d$.
		Since $d^4e^{-cL}\le\rho$, this bounds $D$ and the first part of $F$ as required.
		
		For the second part, $\chi-\chi_*=(3I-3T+T^2)T\chi$. By $L^1$ contraction
		and \eqref{heat},
		\[
		\|\partial_e(\chi-\chi_*)\|_1\le7\|\partial_e T\chi\|_1
		\le C\rho|\Om|\alpha_{d/2}\qquad(e\in\ran X,\ |e|\le1).
		\]
		All $\ell_k$ with $k\le3L$ use only these directions. Thus the derivative
		bound before \eqref{single} gains the required $\rho$ on the middle blocks.
		
		\emph{Weighted norm.} In matrix Hilbert--Schmidt norm the expansion gives
		$|\Pi(O(\xi)-O(\eta))|\le C\sum_{k\le3L}|\ell_k(v)|\le C\sqrt L|Xv|$.
		Since $(1-e^{-r^2})^3\le\min(1,r^6)\le\min(1,r^5)$ for $r\ge0$,
		\[
		|\widehat{\chi_*}(v)|=(1-e^{-|Xv|^2/\rho^2})^3|\widehat\chi(v)|
		\le(\sigma_X(v)/\rho)^5|\widehat\chi(v)|.
		\]
		Hence
		\[
		\|D_*\|_X^2\le K\rho^{-10}\int |Xv|^2|\widehat\chi(v)|^2
		\left(\int\Psi(\xi)\Psi(\xi-v)\db\xi\right)\db v .
		\]
		Use \eqref{overlap} and \eqref{mass} to bound the inner integral by $Kw/(1+|v|^2)$,
		then \eqref{frame} to gain $L/d$.
	\end{proof}
	
	Inserting \eqref{size} in the averaged index bound gives \eqref{cost}, since
	$\rho+(d\rho^{12})^{-1}=2\rho$. This reduces Proposition~\ref{sharp}
	to Proposition~\ref{global}.

\section{Averaging two resolvents}\label{finish}

We prove Proposition~\ref{global}. For \eqref{linear} take any fixed
positive block diagonal $B$ of trace class. Restrict all operators to
copy $i$ and continue $v$ as in Lemma~\ref{local}. Since $\cA$ contains
$1/f$, \eqref{sector} and $\cA(v)\ge I$ give
\[
\im\cA(v+\ii\tau)\ge\frac{c\tau}{L\kappa_i},\qquad
\|(\cA(v+\ii\tau)-S+\ii\nu B_\delta)^{-1}\|\le CL\kappa_i/\tau
\quad(0<\tau\le1).
\]
The second bound follows by testing the operator and its adjoint.
Apply \eqref{avg} to the trace of the inverse against $(B+\delta S)_{ii}$
and take negative imaginary parts. Summing
$K\kappa_i\tn{(B+\delta S)_{ii}}$ over $i$ gives \eqref{linear}.

For \eqref{doubleavg} restrict to the middle copies. Identify a kernel $Z$
with a vector in $\Pi\cH\otimes\overline{\Pi\cH}$ of norm $\|Z\|_2=\HS Z$.
For $R=(\cA-S+\ii B_\delta)^{-1}$ and $U=B_\delta^{1/2}R$ we have
$G_1=U^*U$ by Lemma~\ref{indexlemma}, so
\[
\Tr(G_1ZG_1Z^*)=\HS{UZU^*}^2=\|\cK Z\|_2^2,\qquad \cK=U\otimes\bar U .
\]
Varying two translation coordinates lets us vary the symbols at $\xi,\eta$
independently wherever their Jacobian is nonzero. We retain the determinant
of the projected velocities as a weight, then combine planes to remove it.

\subsection{A common positive operator}

In each coordinate plane of the first $L$ axes take three orthonormal
bases with second axis along either coordinate or their sum.
Let $\pi_\alpha$ give the two coordinates in basis $\alpha$.
Fix all other parameters and vary $z=\pi_\alpha u$ in $[-2,2]^2$.
Then $|u_j|\le2\sqrt2<3$ as allowed in Section~\ref{patch}.
Subscripts $z$ indicate this dependence.

The $TT^*$ argument will pair $\cA_z-\cA_{z'}$ with smooth multipliers
in $\pi_\alpha\xi/L$. Expanding in Fourier modes gives
$\phi=e^{\ii k\cdot\pi_\alpha\xi/L}$, $k\in\mathbb Z^2$, extended by zero
off the middle copies. To combine the planes we need the same $\cK$,
so a single $B\ge B_0$ must control all these modes. Put
\[
\phi_\pm=B_\delta^{\pm1/2}\phi B_\delta^{\mp1/2},\qquad
D_\phi=[\phi,S],\qquad C_\phi=B_\delta^{-1/2}D_\phi B_\delta^{-1/2}.
\]
Our aim is
\begin{equation}\label{controls}
	\|\phi_+\|+\|\phi_-\|+\|C_\phi\|\le K(1+|k|)^4 .
\end{equation}
Indeed $H_z=B_\delta^{1/2}R_zB_\delta^{1/2}$ is a contraction since
$H_z^{-1}-\ii I$ is self-adjoint. Thus $\|U_z\|\le\delta^{-1/2}$.
Expanding $U_z(R_z^{-1}\phi-\phi(R_{z'}^*)^{-1})U_{z'}^*$ gives
\begin{equation}\label{disp}
	U_z(\cA_z-\cA_{z'})\phi U_{z'}^*
	=\phi_+H_{z'}^*-H_z\phi_- -H_z\big(C_\phi+\ii(\phi_++\phi_-)\big)H_{z'}^* .
\end{equation}
Each term separates $z$ from $z'$ and uses \eqref{controls} only once.

Set $\tau_k=cL^{-2}(1+|k|)^{-4}$ and solve on the full direct sum
\[
B=B_0+\sum_{\alpha,k}\tau_k\big(\phi B\phi^*+|D_\phi|\big).
\]
On each middle copy apply \eqref{single} with the profile $s\mapsto e^{\ii |k|s/L}$.
The Fourier transform of its derivative has total variation $2\pi|k|/L$,
so \eqref{mass} gives $\|D_\phi\|_*\le K(1+|k|)\alpha_{d/2} W(d/2)$.
There are $O(L^2)$ bases, so we may take $\sum_{\alpha,k}\tau_k(1+|k|)<1/2$.
As $\|\phi B\phi^*\|_*\le\|B\|_*$, iteration from zero converges by
contraction to a block diagonal $B\ge B_0$ with the required norm bound.
Using $\phi\phi^*\le I$ and $D_{\phi^*}=-D_\phi^*$ for the mode $-k$ gives
\[
\tau_k\phi B_\delta\phi^*\le B_\delta,\qquad
\tau_k|D_\phi|,\ \tau_k|D_\phi^*|\le B_\delta .
\]
Thus $\|\phi_\pm\|\le\tau_k^{-1/2}$ by using $\pm k$ and
$\|C_\phi\|\le\tau_k^{-1}$ by polar decomposition, proving \eqref{controls}.

\subsection{One singular integral at a time}

For $z=(\sigma,\tau)$ let $L_z$ on the second factor be bounded and measurable,
with $\int L_z^*L_z\dd\tau\le KI$ for each $\sigma$.
For $F=F(z,z',\pi_\alpha\xi/L,\pi_\alpha\eta/L)$ consider
\begin{equation}\label{hilb}
	(U_z\otimes L_z)
	\frac{\cA_z(\xi)-\cA_{z'}(\xi)}{\sigma-\sigma'}\,F
	(U_{z'}\otimes L_{z'})^* .
\end{equation}
For $\|F\|_{C^{8,1}([-3,3]^n)}\le K$, $n\le8$, this kernel on
$|\sigma-\sigma'|\ge h$ has operator norm at most $K$ on vector-valued
$L^2(\dd z)$, uniformly in $h>0$. This also holds with $z_1=z'_1$
fixed, $\sigma=z_2$ and the second factor omitted.

Since $|\pi_\alpha\xi|,|\pi_\alpha\eta|\le L$, we can cut $F$ off smoothly
outside $[-2,2]^n$ with support in $(-3,3)^n$ and extend it $2\pi$-periodically.
The ninth weak derivatives are bounded, so Parseval gives
\[
\sum_{k\in\mathbb Z^n}(1+|k|)^4|\widehat F_k|
\le C\|F\|_{H^9}\Big(\sum_k(1+|k|)^{-10}\Big)^{1/2}\le K .
\]
Apply \eqref{disp} to the $\xi$ part of each mode. Up to $K(1+|k|)^4$
this leaves contractions $C_1(z),C_2(z')^*$ including the phases in $z,z'$,
and a unitary multiplier $M$ in $\eta$. Put
$(J_{i,\sigma}v)(\tau)=(C_i(z)\otimes L_z)v$.
Then $J_{i,\sigma}^*J_{i,\sigma}\le I\otimes\int L_z^*L_z\dd\tau\le KI$,
and each term acts by
\[
f\longmapsto J_{1,\sigma}(I\otimes M)
\int_{|\sigma-\sigma'|\ge h}
\frac{J_{2,\sigma'}^*f(\sigma',\cdot)}{\sigma-\sigma'}\dd\sigma' .
\]
The truncated Hilbert transform is uniformly bounded by Plancherel
after zero extension, since $\sup_{a<b}|\int_a^b(\sin t)/t\dd t|<\infty$.
In one variable use $J_{i,\sigma}=C_i(z)$ and omit $M$.
An extra $f(z)g(z')m(\eta)$ in \eqref{hilb} costs
$\|f\|_\infty\|g\|_\infty\|m\|_\infty$ by absorption into $C_1,C_2,M$.

\subsection{The midpoint identity and the two averages}

With $\theta=\eps/L$ and $\bar z=(z+z')/2$ put
\[
\xi_z=\pi_\alpha(\xi+r_z)=\pi_\alpha\xi+\theta z,\qquad
\eta_z=\pi_\alpha\eta+\theta z,\qquad d_z=\det(\xi_z,\eta_z).
\]
Set $s_z=s_{r_z,x}(\xi)$ and $\Phi_\xi(s)=y\Psi(\xi)/f(t-c_ts)$,
so $\cA_z(\xi)=\Phi_\xi(s_z)$. Since $s_z$ is quadratic with gradient
$2\theta\xi_z$ and $d_z$ is affine,
\begin{align}
	\cA_z(\xi)-\cA_{z'}(\xi)&=(z-z')\cdot\xi_{\bar z}\,\ell_{zz'}(\xi),
	\qquad d_{\bar z}=(d_z+d_{z'})/2,\label{mid}\\
	\ell_{zz'}(\xi)&=2\theta\int_0^1\Phi_\xi'(\lambda s_z+(1-\lambda)s_{z'})\dd\lambda .\notag
\end{align}

To split the weight between the two factors of $TT^*$, freeze $\ell_{zz'}$ at
$\ell=\ell_{00}=2\theta c_t q(t-c_ts_0)\cA_0\ge c/L$. We claim
\begin{equation}\label{small}
	m_{zz'}(\xi):=\frac{\ell_{zz'}(\xi)}{\ell(\xi)}
	=1+\sum_j f_j(z)g_j(z')M_j(\xi),\quad
	b:=\sum_j\|f_j\|_\infty\|g_j\|_\infty\|M_j\|_\infty\le C\eps .
\end{equation}
Indeed $\Phi_\xi'(s)/\Phi_\xi'(s_0)$ is a convex combination of
$e^{c_t(s-s_0)/4}$ and $e^{5c_t(s-s_0)/4}$ by the formula for $1/f$.
In the variables $z/2,z'/2$ use the sum of the sup norms of the
coefficients. This norm is submultiplicative and is $O(\eps)$ for
$s_z-s_0=2\theta\pi_\alpha\xi\cdot z+\theta^2|z|^2$ since $|\pi_\alpha\xi|\le L$.
Expanding the exponentials in \eqref{mid} gives \eqref{small} with
$b\le2(e^{C\eps}-1)$, each monomial separating $z$ and $z'$.

\begin{lemma}\label{tt}
	Let $\xi_{z,2},\eta_{z,2}$ be the second coordinates and
	$E_z=U_z\sqrt\ell\,\xi_{z,2}^5$. For any Hilbert--Schmidt kernel $Z$ on
	the middle copies that is independent of $z$,
	\begin{equation}\label{tt2}
		\int E_z^*E_z\dd z_2\le KI\quad(z_1\text{ fixed}),\qquad
		\int\|(E_z\otimes\bar E_z)d_z^5 Z\|_2^2\dd z\le K\|Z\|_2^2 .
	\end{equation}
\end{lemma}

\begin{proof}
	\emph{Producing the midpoint.}
	Take $s=\xi_{z,2}$ or $d_z$, with $s'$ its value at $z'$.
	The product $(ss')^5$ in $TT^*$ need not vanish at $s=-s'$.
	To produce the midpoint in \eqref{mid} without dividing by $s+s'$,
	extend $s^5$ to the row $\mathbf p(s)=s^5(1,\sqrt2\,s e^{-\omega s^2})$
	on $\mathbb C\oplus L^2((0,\infty),\dd\omega)$. Integration gives
	\begin{equation}\label{sign}
		\mathbf p(s)\mathbf p(s')^*
		=(ss')^5\frac{(s+s')^2}{s^2+s'^2}
		=\frac{s+s'}2\,\mathcal Q(s,s'),\qquad
		\mathcal Q(s,s')=\frac{2(ss')^5(s+s')}{s^2+s'^2}.
	\end{equation}
	Set the quotients to zero at the origin. Then $\mathcal Q$ is homogeneous
	of degree nine. Its eighth derivatives extend by zero and have bounded
	gradients off the origin, so $\mathcal Q\in C^{8,1}_{\rm loc}$ as required in \eqref{hilb}.
	
	With the row acting pointwise on the auxiliary factor, set $(Tf)(z)=T_zf$ for
	\[
	T_z=U_z\sqrt\ell\,\mathbf p(\xi_{z,2})\quad\text{in }L^2(\dd z_2),\qquad
	T_z=(E_z\otimes\bar E_z)\mathbf p(d_z)\quad\text{in }L^2(\dd z).
	\]
	Restriction to the scalar summand gives \eqref{tt2} once $\|T\|^2\le K$.
	
	\emph{Restoring the divided difference.}
	Replace each paired factor $\ell$ in $T_zT_{z'}^*$ by $\ell_{zz'}$, giving
	\[
	\mathcal N(z,z')=T_z m_{zz'}(\xi) T_{z'}^*
	\quad\text{or}\quad
	T_z m_{zz'}(\xi)m_{zz'}(\eta) T_{z'}^* .
	\]
	By \eqref{small} one replacement adds $\sum_j f_j T M_j T^*g_j$,
	where $M_j$ acts only on the relevant frequency variable. For two replacements
	multiply the expansions. Since $T$ is bounded for fixed $d,\delta$,
	choosing $\eps$ with $2b+b^2\le1/2$ gives
	\[
	\|\mathcal N-TT^*\|\le(2b+b^2)\|T\|^2
	\quad\Longrightarrow\quad \|T\|^2\le2\|\mathcal N\|.
	\]
	For fixed $d,\delta$ the kernel of $\mathcal N$ is bounded. Deleting a strip
	$|z_j-z'_j|<h$ in an integrated coordinate costs $O_{d,\delta}(h)$
	in operator norm by the Schur test.
	
	\emph{First average.} Fix $z_1=z'_1$. By \eqref{sign} and \eqref{mid},
	\[
	\mathcal N(z,z')=U_z
	\frac{\cA_z(\xi)-\cA_{z'}(\xi)}{z_2-z'_2}
	\mathcal Q(\xi_{z,2},\xi_{z',2})U_{z'}^* .
	\]
	Use \eqref{hilb} for $|z_2-z'_2|\ge h$ and let $h\downarrow0$.
	This proves the first estimate in \eqref{tt2}.
	
	\emph{Second average.}
	Now \eqref{sign} supplies $d_{\bar z}\mathcal Q(d_z,d_{z'})$.
	Write $\Delta z=z-z'$ and $m=m_{zz'}$. Expanding the determinant
	cancels the $\Delta z_2$ terms, so \eqref{mid} gives
	\[
	\Delta z_1\,d_{\bar z}m(\xi)m(\eta)
	=\frac{\cA_z(\xi)-\cA_{z'}(\xi)}{\ell(\xi)}\,\eta_{\bar z,2}m(\eta)
	-\frac{\cA_z(\eta)-\cA_{z'}(\eta)}{\ell(\eta)}\,\xi_{\bar z,2}m(\xi).
	\]
	For $|\Delta z_1|\ge h$ divide by $\Delta z_1$.
	In the first term $1/\ell(\xi)$ cancels the two square roots in
	$E_z,E_{z'}^*$. We obtain \eqref{hilb} with $\sigma=z_1$,
	$L_z=\bar E_z$, the extra factor $m(\eta)$ and
	\[
	F=\mathcal Q(d_z,d_{z'})\,\eta_{\bar z,2}(\xi_{z,2}\xi_{z',2})^5 .
	\]
	The first estimate in \eqref{tt2} supplies the bound on $L_z$.
	Both uses of $\mathcal Q$ satisfy the $C^{8,1}$ bound by homogeneity,
	since the polynomial arguments in the scaled variables have coefficients
	bounded by powers of $L$. Expand $m(\eta)$ by \eqref{small} and apply
	\eqref{hilb} term by term to get $K(1+b)$. Exchanging factors and
	conjugating gives the other term with its sign, since
	$\mathcal Q(-s,-s')=-\mathcal Q(s,s')$.
	Add the terms before restoring the common strip in $\mathcal N$ as
	$h\downarrow0$. This proves \eqref{tt2}.
\end{proof}

\subsection{Removing the velocity factors}

\begin{proof}[Proof of \eqref{doubleavg}]
	Assume $\|Z\|_X<\infty$. For $v=\xi-\eta$ and each basis $\alpha$ put
	\[
	p_\alpha=d_z\,\xi_{z,2}\eta_{z,2},\qquad z=\pi_\alpha u,\qquad
	q_\alpha=\frac{p_\alpha}{\sigma_X(v)},\qquad q_*=\max_\alpha|q_\alpha| .
	\]
	We discard the null set $Xv=0$ and use variable inputs to remove $p_\alpha^5$.
	
	\emph{Variable inputs.} In $\Av_\alpha'$ replace the two original densities in the plane
	of $\alpha$ by Lebesgue measure on $[0,1]^2$. For $Y$ of class $C^2$ in
	these coordinates in Hilbert--Schmidt norm,
	\begin{equation}\label{variable}
		\Av\|\cK p_\alpha^5 Y\|_2^2
		\le K\sum_{|\beta|\le2}\Av_\alpha'\|\partial^\beta Y\|_2^2 .
	\end{equation}
	For $Y$ independent of $z$ use
	\[
	\cK p_\alpha^5Y=(E_z\otimes\bar E_z)d_z^5
	(\ell^{-1/2}\otimes\ell^{-1/2})Y
	\]
	and \eqref{tt2}. Indeed $\ell\ge c/L$ is independent of $z$, and
	the rotated square lies in $[-2,2]^2$ with bounded density.
	For variable $Y$ apply in each coordinate the identity
	\[
	Y(s)=\int_0^1\big[Y(b)+(b-\one_{\{b>s\}})Y'(b)\big]\dd b .
	\]
	This gives four fixed inputs at each integration point with at most
	one derivative per coordinate and scalar coefficients bounded by one.
	Cauchy--Schwarz and the fixed-input bound give \eqref{variable}.
	
	\emph{Division by the weights.} For $h>0$ put
	\[
	P_h=h^{10}+\sum_\gamma q_\gamma^{10},\qquad
	Y_{\alpha,h}=\frac{q_\alpha^5}{P_h}\frac{Z}{\sigma_X(v)^5},\qquad
	\sum_\alpha p_\alpha^5Y_{\alpha,h}=\left(1-\frac{h^{10}}{P_h}\right)Z .
	\]
	Since $d_z=\det(\pi_\alpha v,\eta_z)$, differentiating $p_\alpha$ retains
	the factor $\pi_\alpha v$. Thus $|\partial^\beta q_\alpha|\le K$ for
	$|\beta|\le2$ by $|\pi_\alpha v|\le |Xv|$ and the middle patch bounds.
	
	The quotient $q_\alpha^5/P_h$ is homogeneous of degree $-5$ in the $q_\gamma$ and $h$.
	On $\max(q_*,h)=1$ we have $P_h\ge1$, so derivatives through order two
	are bounded by $K$. Scaling and the chain rule give
	\[
	\left|\partial^\beta\frac{q_\alpha^5}{P_h}\right|
	\le K(1+q_*^{-7})\qquad(|\beta|\le2).
	\]
	For fixed $h>0$ the derivatives are bounded since $P_h\ge h^{10}$,
	so $Y_{\alpha,h}$ is $C^2$ in tensor norm. For a uniform bound in
	\eqref{variable} it suffices to show $\Av_\alpha' q_*^{-14}\le K$.
	
	\emph{Small determinants.}
	Let $a=X(\xi+r)$, $b=X(\eta+r)$ and $M_{ij}=a_i b_j-a_j b_i$. We claim
	\[
	\sigma_X(v)q_*\ge c\max_{j,k}|M_{jk}|.
	\]
	For a nonzero maximal minor $M_{jk}$ the identity
	$a_i M_{jk}=a_j M_{ik}-a_k M_{ij}$ gives
	$|a_j|+|a_k|\ge\max_i|a_i|\ge1/64$ by the middle patch supports,
	and likewise for $b$. In this plane $|d_z|=|M_{jk}|$.
	Each nonzero vector is orthogonal to at most one of the three second axes.
	By compactness on two unit circles some axis gives both projections
	at least $c$ in modulus. This proves the claim.
	
	Choose $j\le L$ with $|v_j|\ge|Xv|/\sqrt L$. Fixing $u_j$ gives
	$M_{ji}=v_j b_i-v_i b_j=\theta v_j(u_i-c_i)$ for $i\ne j$,
	where $c_i$ depends only on $\xi,\eta,u_j$. For any $15$ such indices
	$I\subset\{1,\ldots,L\}\setminus\{j\}$,
	\[
	q_*\ge\frac{c\theta}{\sqrt L}\max_{i\in I}|u_i-c_i|,
	\qquad q_*^{-14}\le K\prod_{i\in I}|u_i-c_i|^{-14/15}.
	\]
	Integrate using the bounded densities and
	$\sup_{a\in\R}\int_0^1|s-a|^{-14/15}\dd s<\infty$.
	
	Since $\cK$ is common to all $O(L^2)$ bases, Cauchy--Schwarz, \eqref{variable}
	and Fubini give
	\[
	\Av\|\cK((1-h^{10}/P_h)Z)\|_2^2
	\le K\sum_\alpha\Av\|\cK p_\alpha^5Y_{\alpha,h}\|_2^2\le K\|Z\|_X^2 .
	\]
	The inverse moment bound gives $q_*>0$ almost everywhere.
	For fixed $\delta$, $\|\cK\|\le\delta^{-1}$, so dominated convergence
	as $h\downarrow0$ proves \eqref{doubleavg} and completes the proof of Proposition~\ref{global}.
\end{proof}


\begin{thebibliography}{99}
	
	\bibitem{B}
	F.~A. Berezin,
	\href{https://doi.org/10.1070/SM1972v017n02ABEH001504}{Convex operator functions},
	\emph{Math. USSR-Sb.} \textbf{17} (1972), 269--277.
	
	\bibitem{FLPS}
	N. Filonov, M. Levitin, I. Polterovich and D.~A. Sher,
	\href{https://doi.org/10.1007/s00222-023-01198-1}{P\'olya's conjecture for Euclidean balls},
	\emph{Invent. Math.} \textbf{234} (2023), 129--169.
	
	\bibitem{FLPSA}
	N. Filonov, M. Levitin, I. Polterovich and D.~A. Sher,
	\href{https://doi.org/10.1112/jlms.70425}{P\'olya's conjecture for Dirichlet eigenvalues of annuli},
	\emph{J. Lond. Math. Soc.} (2) \textbf{113} (2026), no.~2, e70425.
	
	\bibitem{FL}
	R.~L. Frank and S. Larson,
	\href{https://doi.org/10.1002/cpa.70019}{Semiclassical inequalities for Dirichlet and Neumann Laplacians on convex domains},
	\emph{Comm. Pure Appl. Math.} \textbf{79} (2026), 762--822.
	
	\bibitem{FLP}
	R.~L. Frank, S. Larson and P. Pfeiffer,
	\href{https://doi.org/10.4171/JST/589}{Improved semiclassical eigenvalue estimates for the Laplacian and the Landau Hamiltonian},
	\emph{J. Spectr. Theory} \textbf{16} (2026), 243--270.
	
	\bibitem{F}
	L. Friedlander,
	On the Weyl asymptotic formula for Euclidean domains of finite volume,
	\href{https://arxiv.org/abs/2106.07690}{arXiv:\allowbreak 2106.07690} (2021).
	
	\bibitem{GJL}
	Z. Gan, R. Jiang and F. Lin,
	The improved Berezin--Li--Yau inequality and Kr\"oger inequality and consequences,
	\emph{Sci. China Math.} (2026),
	\href{https://doi.org/10.1007/s11425-025-2522-x}{doi:10.1007/s11425-025-2522-x}.
	
	\bibitem{HJLW}
	X. He, R. Jiang, F. Lin and Z. Wang,
	New qualitative and quantitative estimates for Neumann eigenvalues toward P\'olya's conjecture,
	\href{https://arxiv.org/abs/2610.19455}{arXiv:\allowbreak 2610.19455} (2026).
	
	\bibitem{HTW_Riesz}
	X. He, Q. Tang and Z. Wang, Strict semiclassical bounds for Riesz means of order $1/2$, in preparation. 
		% Working title of the companion to the present paper.
		
	\bibitem{HTWhighN}
	X. He, Q. Tang and Z. Wang,
	The Neumann P\'olya inequality in sufficiently high dimensions,
	in preparation.
	
	\bibitem{HW}
	X. He and Z. Wang,
	\href{https://doi.org/10.1093/imrn/rnag182}{P\'olya's conjecture for thin products},
	\emph{Int. Math. Res. Not. IMRN} (2026), no.~16, rnag182.
	
	\bibitem{JL}
	R. Jiang and F. Lin,
	\href{https://doi.org/10.1002/cpa.70058}{P\'olya's conjecture up to $\varepsilon$-loss and quantitative estimates for the remainder of Weyl's law},
	\emph{Comm. Pure Appl. Math.} (2026), e70058.
	
	\bibitem{L}
	A. Laptev,
	\href{https://doi.org/10.1006/jfan.1997.3155}{Dirichlet and Neumann eigenvalue problems on domains in Euclidean spaces},
	\emph{J. Funct. Anal.} \textbf{151} (1997), 531--545.
	
	\bibitem{LY}
	P. Li and S.-T. Yau,
	\href{https://doi.org/10.1007/BF01213210}{On the Schr\"odinger equation and the eigenvalue problem},
	\emph{Comm. Math. Phys.} \textbf{88} (1983), 309--318.
	
	\bibitem{Li}
	Y. Li,
	P\'olya's conjecture for Dirichlet eigenvalues of spherical shells and Aharonov--Bohm annuli,
	\href{https://arxiv.org/abs/2610.27707}{arXiv:\allowbreak 2610.27707} (2026).
	
	\bibitem{LZ}
	K. Liu and L. Zhang,
	P\'olya inequalities on thin planar networks,
	\href{https://arxiv.org/abs/2611.19186}{arXiv:\allowbreak 2611.19186} (2026).
	
	\bibitem{MPPP}
	M. Miranda Jr., D. Pallara, F. Paronetto and M. Preunkert,
	\href{https://doi.org/10.5802/afst.1142}{Short-time heat flow and functions of bounded variation in $\mathbf R^N$},
	\emph{Ann. Fac. Sci. Toulouse Math.} (6) \textbf{16} (2007), 125--145.
	
	\bibitem{P54}
	G. P\'olya,
	\href{https://doi.org/10.1515/9781400823727}
	{\emph{Mathematics and Plausible Reasoning}},
	Vol.~II, \emph{Patterns of Plausible Inference},
	Princeton University Press, Princeton, NJ, 1954.
	
	\bibitem{P}
	G. P\'olya,
	\href{https://doi.org/10.1112/plms/s3-11.1.419}{On the eigenvalues of vibrating membranes},
	\emph{Proc. London Math. Soc.} (3) \textbf{11} (1961), 419--433.
	
	\bibitem{TW}
	Q. Tang and Z. Wang,
	Strict Dirichlet P\'olya inequality for simply connected planar domains,
	\href{https://arxiv.org/abs/2610.13139}{arXiv:\allowbreak 2610.13139} (2026).
	
	\bibitem{TWN}
	Q. Tang and Z. Wang,
	Strict Neumann P\'olya inequality for simply connected planar Lipschitz domains,
	\href{https://arxiv.org/abs/2612.14211}{arXiv:\allowbreak 2612.14211} (2026).
	

	\bibitem{Weyl}
	H. Weyl,
	\href{https://geodesic.mathdoc.fr/item/NGWGMP_1911__1911_58792/}
	{Ueber die asymptotische Verteilung der Eigenwerte},
	\emph{Nachr. Ges. Wiss. G\"ottingen, Math.-Phys. Kl.}
	(1911), 110--117.
	
\end{thebibliography}
\end{document}